\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=33mm,vmargin=33mm,headheight=17pt,footskip=13mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{tikz,fancyhdr,booktabs,array}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{19,47,71}
\definecolor{sea}{RGB}{0,99,95}
\definecolor{rust}{RGB}{163,61,26}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The Monotone Span Complexity of CLIQUE at Every Threshold},
pdfauthor={David Ganz},pdfsubject={Restricted edge sets, uniform hypergraphs and the cost of selecting a program},
pdfkeywords={span programs, monotone complexity, clique, hypergraphs, transversals, lifting, mutual information}}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\eps}{\varepsilon}
\newcommand{\calA}{\mathcal A}

\newcommand{\calD}{\mathcal D}

\newcommand{\calL}{\mathcal L}

\newcommand{\calP}{\mathcal P}

\newcommand{\calX}{\mathcal X}
\newcommand{\calY}{\mathcal Y}
\newcommand{\cl}{\mathrm{CLIQUE}}
\newcommand{\msp}{\mathrm{mSP}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ch}{\operatorname{char}}
\newcommand{\Bin}{\operatorname{Bin}}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}

\newcommand{\ip}[2]{\left\langle #1,#2\right\rangle}

\allowdisplaybreaks[2]
\pdftrailerid{}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}The Monotone Span Complexity\\[3pt]of CLIQUE at Every Threshold\par}
\medskip
{\large\color{sea}Restricted edge sets, uniform hypergraphs\\and the cost of selecting a program\par}
\medskip
{\large David Ganz\par}
\smallskip
December 2026
\end{center}
\begin{abstract}
Fix any set of graph edges incident to $t$ vertices in total.
Fixing all other edges gives a restriction of the $k$-clique
predicate on $v$ vertices. Over every field, the maximum monotone
span program size of such a restriction has logarithm, after
adding one, of order
\[
 \log(t+2)+\min\{v-k,\ k\log(1+t/k)\}.
\]
The same estimate holds for uniform hypergraphs of every fixed
uniformity. One restriction gives the lower bound in all
characteristics. We also determine the additional cost on the
whole cube, on the logarithmic scale, of forbidding negative
literals on the specified edges. For the full graph problem
at any fixed positive distance from the maximum threshold,
we obtain size of order $v^2$ over infinite fields and
$v^2\log v$ over each fixed finite field.

The upper bound for large cliques follows from an interpolation
criterion for bounded transversals. For the lower bound we place
a constraint system with a growing alphabet on the given edges.
A truncated character sum gives rank bounds on a pair of input orbits. This yields explicit distributions
against programs allowed errors on both sides.

For the hard restrictions, choosing small programs after seeing
independent positive inputs costs information of order the
displayed minimum per input under exponentially small false
positive budgets. We determine this cost also for larger
error budgets, down to a constant number of bits per input.
We give a sharp comparison between the
positive and negative laws when the field may also be chosen.
\end{abstract}

\newpage
\tableofcontents

\section{The role of the incident vertices}\label{sec:main}

Suppose that an algorithm for detecting a clique is allowed to
use both the presence and the absence of edges, except on a
specified set $E$, where it can use only presence. Consider the
following two choices for $E$ on a large vertex set.
The first consists of $p$ disjoint edges. The second consists
of all pairs in a set of about $\sqrt{2p}$ vertices. For the
threshold of half the vertices, which restriction of the
algorithm is more expensive?

For span programs there is a precise sense in which the matching
is the more severe restriction. By fixing other edges, one can
force size $2^{\Omega(p)}$ in the first case. In the second case
every such restriction has size $2^{O(\sqrt p)}$.
The distinction persists for sets of edges with no regularity,
and over fields of every characteristic. The relevant count is
the number of vertices touched.

\subsection{The two models}

Write $[v]=\{1,\ldots,v\}$. For $2\le d\le k\le v$ consider the
Boolean function
\[
 f_{v,k,d}(x)=
 \bigvee_{\substack{K\subseteq[v]\\ |K|=k}}\;
 \bigwedge_{e\in\binom Kd} x_e ,
       \qquad x\in\{0,1\}^{\binom{[v]}d}.
\]
Here $\binom Kd$ denotes the family of $d$-subsets of $K$.
For $d=2$ this is the ordinary $\cl$ function. A span program
over a field $F$ assigns vectors to literals and accepts if the
available vectors span a fixed target. Its size counts vectors,
with multiplicity. A program is monotone if all labels are
positive. Precise conventions appear in
Section~\ref{sec:algebra}.

Fix $E\subseteq\binom{[v]}d$. Put
\[
 p=|E|,\qquad T=\bigcup_{e\in E}e,\qquad
 t=|T|,\qquad q=v-k .
\]
Two costs will be used throughout.
\begin{itemize}
\item $W_F(E)$ is the maximum, over settings of all bits outside
$E$, of the minimum monotone span size of the resulting function
on $E$. One may also fix any further subset of $E$ without
changing this maximum.
\item $S_F(E)$ is the minimum size on the full input cube when
the only permitted label on a bit in $E$ is its positive
literal. Both labels are available on all other bits.
\end{itemize}
The first cost allows a different program after each setting.
The second uses a single program. In both models a constant
costs one. We write $\log$ for the binary logarithm and $\ln$
for the natural logarithm. The relation $\asymp_d$ denotes
bounds in both directions by positive constants depending
only on $d$.

\begin{main}[All thresholds]\label{thm:main}
Put
\begin{equation}\label{eq:B}
                  B=\min\{q,\ k\log(1+t/k)\}.
\end{equation}
Uniformly in $v,k,E$ and the field $F$,
\begin{align}
 \log(1+W_F(E))&\asymp_d \log(t+2)+B,\label{eq:w}\\
 \log(1+S_F(E))&\asymp_d \log(1+S_F(\varnothing))+B.
                                                    \label{eq:s}
\end{align}
There is one setting outside $E$ giving the lower estimate in
\eqref{eq:w} for every field.
\end{main}

Thus a family of these restricted functions has polynomial
size in $v$, uniformly over the settings, exactly when
$B=O_d(\log v)$. On the full input cube one needs in addition
polynomial unrestricted size. The term $S_F(\varnothing)$ in
\eqref{eq:s} is retained throughout. In particular we obtain
no lower bound on unrestricted span programs from the
comparison alone.

Taking $E=\binom{[v]}d$ in \eqref{eq:w} gives, in particular,
\begin{equation}\label{eq:full}
 \log(1+\msp_F(f_{v,k,d}))
 \asymp_d \log(v+2)+\min\{v-k,k\log(1+v/k)\}.
\end{equation}
For $k\le v/2$ the minimum has order $k\log(v/k)$.
For $k\ge v/2$ it has order $v-k$, reaching zero at $k=v$.
In this last range a bound by enumeration of all $k$-sets
could lose an unbounded factor in the exponent.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=10cm,y=5cm,font=\small]
\draw[ink,->] (0,0)--(1.06,0) node[right]{$k/v$};
\draw[ink,->] (0,0)--(0,.71) node[above]{$B/v$};
\draw[ink!40,densely dashed] (.25,0)--(.25,.59);
\draw[ink!40,densely dashed] (.5,0)--(.5,.53);
\draw[ink!40,densely dashed] (.75,0)--(.75,.28);
\draw[sea,very thick] (0,0)--(.002,.01794);
\draw[sea,very thick,domain=.002:1,samples=160] plot (\x,{min(1-\x,\x*ln(1+1/\x)/ln(2))});
\draw[rust,thick] (0,0)--(.002,.0113);
\draw[rust,thick,domain=.002:1,samples=160] plot (\x,{min(1-\x,\x*ln(1+.1/\x)/ln(2))});
\foreach \x/\a in {.25/{1/4},.5/{1/2},.75/{3/4},1/{1}}
 \draw[ink] (\x,.01)--(\x,-.01)node[below]{$\a$};
\node[sea] at (.59,.49) {$t=v$};
\node[rust] at (.55,.20) {$t=v/10$};
\end{tikzpicture}
\caption{The exponential term for two densities of incident vertices.
The final linear part comes from the budget of omitted vertices.}
\label{fig:curve}
\end{figure}

\subsection{Distinguishing two populations of graphs}

There is a distributional version in which the tests can
make errors. For a law $\mu$ on inputs and a program $A$,
write $\mu(A)$ for its acceptance probability. Write $w(A)$ for
its size. Let
\begin{equation}\label{eq:smin}
                   s=\min\{k,t,q\}.
\end{equation}
Our distributional assertions assume large $s$. This forces
$B$ to be large but still allows $B$ to be small compared with
$\log(t+2)$, as when $t=v$ and $q$ grows very slowly.

\begin{main}[Simultaneous tests]\label{thm:tests}
Fix $d$ and $J\ge2$, and choose the first $J$ primes
$\mathcal P$. For $s$ sufficiently large in terms of $d,J$,
one restriction with free bits in $E$ has a law $\mu$ on minimal positive inputs and
laws $\nu_b$ on negative inputs for $b\in\mathcal P$ with the
following properties. For a constant $c=c(d,J)>0$ and every
monotone span program $A$ over any field $F$,
\begin{equation}\label{eq:adv}
 \mu(A)\le \nu_b(A)+2^{-cB}w(A)
       \qquad (b\in\mathcal P,\ \ch F\ne b).
\end{equation}
Each law is uniform on an orbit of a common group of
permutations of the input bits. The group preserves the
restricted function. Its positive orbit has at most
$2^{O_{d,J}(B)}$ points. The laws are specified by independent
uniform choices of symbols, given a bounded-degree graph
constructed in the proof.
\end{main}

For a fixed field, one compatible negative law suffices.
A single negative law $\nu=J^{-1}\sum_b\nu_b$ tests programs
even if the field varies from program to program. We have
\begin{equation}\label{eq:mix}
              \mu(A)\le\frac{J}{J-1}\nu(A)+2^{-cB}w(A).
\end{equation}
The coefficient is best possible for this mixture up to a
vanishing error. In characteristic $b$ a small program accepts
every positive and rejects all of $\nu_b$. This last assertion
uses a linear system with one variable per available option.
We prove it in Section~\ref{sec:exception}.

\subsection{Choosing the program after seeing the input}

A fixed program receives the same vector list on every input.
Suppose instead that the list can be chosen after seeing the
input. It can then describe a certificate for that input. We
measure this dependence by mutual information in bits.

\begin{main}[Information cost]\label{thm:info}
In Theorem~\ref{thm:tests} take $J=2$. Let $Z_1,\ldots,Z_L$
be independent with law $\mu$. A randomized rule sees the whole
tuple and chooses monotone programs $A_1,\ldots,A_L$, possibly
over different fields. For some $c_0=c_0(d)>0$ impose the
budgets
\[
  \frac1L\sum_i \E w(A_i)\le 2^{c_0B},\qquad
  \frac1L\sum_i \E\nu(A_i)\le 2^{-c_0B}.
\]
Among the rules with
$L^{-1}\sum_i\Pr[A_i(Z_i)=1]\ge1/2$, the least mutual
information between the inputs and the choices is
$\Theta_d(LB)$. The upper estimate holds with perfect success,
no false positives on any negative input and $O_d(s)$
vectors per choice.
\end{main}

The negative test in each budget uses a fresh independent
sample. A correlated pair of positive and negative samples
would give a different optimization problem. The lower bound
counts only information retained by the resulting tests. It
already holds for their finite Boolean profiles.

We also give an exact finite-dictionary version of the
information problem and the corresponding rate for deterministic
lists. For a general monotone function, a minimax argument
constructs a hard pair of distributions from exact size alone.
This gives a characterization of polynomial monotone span size over
any sequence of fields. The explicit orbits in
Theorem~\ref{thm:tests} give more detailed information for
clique restrictions, including the role of the characteristic.

\section{Context and organization}\label{sec:context}

\subsection{Span programs and lower bounds}

The model is that of Karchmer and Wigderson \cite{KWspan}.
The search for a coordinate witnessing disagreement between a
positive and a negative input also occurs in their communication
approach to monotone depth \cite{KW}. The relevant algebraic
form of this search is a decomposition of the all-ones matrix
into matrices supported on coordinate rectangles. We use the
rank method of Razborov \cite{RazMatrix} and the span program
characterization of G\'al \cite{Gal}. For other early bounds
and variants of the rank problem see Beimel, G\'al and Paterson
\cite{BGP} and G\'al and Pudl\'ak \cite{GP}.

Babai, G\'al and Wigderson \cite{BGW} and Babai et al.\
\cite{BGK} obtained superpolynomial lower bounds. The transfer
to clique by monotone projections is discussed in
\cite{BGW,Gal}. Such a transfer has to account for the number
of vertices and the clique threshold in the resulting instance.
Here a third parameter matters. Even the positions of the free
input bits can be prescribed in advance, up to discarding
some of the permitted positions. No variable needs to be
copied or negated in the restriction.

The connection with proof complexity is important for obtaining
exponential bounds. Robere, Pitassi, Rossman and Cook
\cite{RPRC} used lifted search problems to separate real
monotone span programs from monotone circuits. Pitassi and
Robere \cite[Theorem~4 and Lemma~5]{PR17} proved strongly
exponential lower bounds for a tuple availability problem.
Their construction uses expanding graphs and a parity
contradiction. Pitassi and Robere
\cite[Theorems~1.1 and 1.2]{PR18} related monotone span size to
Nullstellensatz degree through lifting over arbitrary fields.
This includes a general degree-to-rank method extending the
pattern matrix technique of Sherstov \cite{Sher}.

One comparison is worth making explicit. For real programs
at the middle threshold with all edges free, a linear exponent
already follows from the construction in
\cite[Definition~3 and Theorem~4]{PR17}. Use one part of
vertices per constraint and one vertex per local tuple.
Adjacency between parts tests consistency. A single mandatory
vertex tests tuple availability by its incident edges. This
uses linearly many vertices in the number of table bits.
Starting with a sufficiently small constant times $v$ table
bits leaves room both to pad the clique to $\floor{v/2}$ with
mandatory vertices and to isolate the remaining vertices.
Section~\ref{sec:place} proves the corresponding reduction
with prescribed edge positions. Our focus is the simultaneous
dependence on $k,t,v$, including small and large thresholds.

We give a direct character calculation to
retain the alphabet dependence and to make the negative instances
a single orbit for each prime. The two changes interact. A single
distinguished symbol per variable suffices for the negative law,
even as the alphabet grows. Terms with a zero frequency disappear
under a tensor product of differences in those symbols.
For the uniform results we choose the graph and the predicate
before choosing the field. Only the negative test used in the
lower bound has to be compatible with the characteristic.

The dependence of monotone span complexity on the ground field
was studied by Beimel and Weinreb \cite{BW} and in
\cite{PR18}. A linear combination of local equations can be
cheap in the characteristic of those equations. We exhibit
this effect within a single clique restriction by changing the
distribution on its negative inputs. It gives the exact limiting
cost of combining an arbitrary fixed number of our modular tests.

\subsection{Other measures for clique}

Monotone circuit bounds for clique form a separate line of
work, beginning with the approximation method of Razborov
\cite{RazClique} and the exponential bounds of Alon and Boppana
\cite{AB}. See also Cavalar, Kumar and Rossman \cite{CKR}
for bounds from robust sunflowers and B{\l}asiok and
Meierh\"ofer \cite{BM} for approximation of the clique number.
The laws here are supported on restrictions encoding local
constraints. A monotone circuit can share a gate across many
different uses, whereas the elementary conversion of a monotone
formula to a span program pays for every leaf. This distinction
prevents an inference of monotone circuit lower bounds from
Theorem~\ref{thm:main}.

A recent result of Sheshadri \cite[Theorem~1.4(a)]{Shesh}
gives a cost lower bound of $2^{\Omega(v^{1/(3+\eta)})}$
for half-clique, for fixed rational $0<\eta\le1$, in a circuit
model allowing composition of linear programs and monotone span
programs over different fields. In the single-program model our
exponent at this threshold is linear in $v$ when $t=v$.
Our proof uses a single ground field for the rank argument on
each program. It gives no comparable bound for a circuit with
several such programs as gates.

The large-clique end of our estimate is an upper bound for a
small hitting set problem after taking the complement. We give
a homogeneous certificate using evaluations of a polynomial
whose roots encode the hitting set. The ideal criterion also
applies to arbitrary linear forms in general position. The
degree we use agrees with the socle bound for a homogeneous
complete intersection of the same degrees. We give elementary
proofs of the bound and its sharpness, using only products of
linear forms. For background on homogeneous ideals and complete
intersections see Eisenbud \cite{Eisenbud}.

\subsection{Approximation and information}

An error in our distributional setting is the wrong answer to
an exact span test. The approximation models of Ito and Jeffery
\cite{IJ} and Jeffery \cite{Jeffery} involve other relaxations
of the span condition and serve different purposes. Here
symmetry allows us to turn average distinguishing advantage
into exact separation by taking a threshold of translates.
The finite-field cost of this step is controlled explicitly.

For functions without symmetry we use minimax and threshold
amplification. Compare Yao's minimax principle \cite{Yao} and
the work of Ben-David and Blais \cite{BB} on distributions
hard at many advantages. We use an asymmetric penalty for
false positives, with a cost divided by the number of vectors.
Poisson sampling makes the total expected number of vectors
independent of the distribution of sizes. A finite field
extension then suffices for the final threshold.

Our last estimates use standard information inequalities
\cite{CT} and view selection as a rate-distortion problem with
a binary success table. The fixed-list problem is also a
covering problem. Its fractional version explains the common
exponent. The relevant background includes Shannon's coding
theorem with a fidelity criterion \cite{Shannon}, K\"orner's
graph entropy \cite{Korner}, entropy splitting for perfect graphs
\cite{CKLMS} and the comparison of integral and fractional
covers \cite{Lovasz,Stein}. We supply direct finite proofs
and apply them to the restrictions constructed here.

\subsection{Organization of the proofs}

Section~\ref{sec:algebra} records the elementary operations and
the rank inequality. Sections~\ref{sec:ideal} and \ref{sec:upper}
prove the upper bounds. The lower bound has three separate parts.
Section~\ref{sec:place} puts a local assignment problem on the
prescribed edges. Sections~\ref{sec:instances} and \ref{sec:rank}
choose the problem and prove its rank bound.
Section~\ref{sec:combine} optimizes the parameters and completes
Theorem~\ref{thm:main}.

Sections~\ref{sec:profiles} and \ref{sec:circuit} describe
consequences for restrictions. Sections~\ref{sec:minimax}--%
\ref{sec:exception} give the distributional estimates and prove
Theorem~\ref{thm:tests}. Sections~\ref{sec:selection}--\ref{sec:dictionary}
concern adaptive choice, information, and lists.
Section~\ref{sec:multiplicity} uses localized cost bounds to
separate the contribution per edge from the number of edges. We state in each application
which field, law and error parameter can vary.

\section{Algebra of the model}\label{sec:algebra}

\subsection{Inputs, vectors and restrictions}

A program over $F$ consists of a finite-dimensional $F$-space
$V$, a nonzero target $\tau\in V$, vectors $a_1,\ldots,a_w\in V$
and labels $\ell_1,\ldots,\ell_w$. A label is a literal
$x_i$ or $1-x_i$. The test on a Boolean input $x$ is
\begin{equation}\label{eq:span}
           \tau\in\spn_F\{a_j:\ell_j(x)=1\}.
\end{equation}
Repeated labels and linearly dependent lists are allowed.
Constants can be used as special programs of cost one, and
simplified in Boolean compositions. A program of positive size
will mean either a vector list of positive length or one of
these two special tests. A zero-length list rejects everywhere,
so no constant requires a separate lower-bound argument.
The size convention is convenient on subcubes of dimension zero.

An input bit is relevant if changing it alone can change the
answer. A relevant bit must label a vector in one of the
permitted polarities. This proves the elementary bound by
the number of relevant bits. On a promised set only the
behavior on that set is prescribed. A separator accepts all
members of a positive list and rejects all members of a negative
list. No behavior is required elsewhere.

\begin{lemma}[Restrictions]\label{lem:restrict}
Fix any input bits of a program. There is a program on the
remaining bits of no greater cost, using only surviving
literals. In particular,
\[
                 S_F(E)\ge W_F(E).
\]
\end{lemma}
\begin{proof}
Discard vectors with false constant labels. Quotient $V$ by
the span of those with true constant labels, projecting the
target and the remaining vectors. Membership in the projected
span is equivalent to membership in the original span after
allowing the true constant vectors. A zero projected target
gives constant acceptance. If no vectors remain we can likewise
use a constant. The inequality follows since all labels left
after fixing the complement of $E$ are positive.
\end{proof}

This lemma also proves the assertion about fixing further bits
of $E$ in the definition of $W_F(E)$. In using a lower bound on
a smaller subcube, the extension to a setting of the complement
of $E$ just forgets the further fixed bits.

\subsection{Changing fields and taking the dual}

\begin{lemma}[Scalars]\label{lem:scalar}
Extending scalars from $F$ to a field $K$ preserves the answers
of a program. Conversely a program over an extension $K/F$ of
finite degree $l$ can be realized over $F$ at cost at most $l$
times its size with the same allowed labels.
\end{lemma}
\begin{proof}
A span membership test compares two ranks, one with the target
appended as a column. The ranks are unchanged under extension,
as seen from the minors. In the other direction choose a basis
$u_1,\ldots,u_l$ of $K/F$. Regard the ambient space as an
$F$-space and replace each $a_j$ by $u_1a_j,\ldots,u_la_j$,
all with its original label. These vectors supply precisely all
$K$-multiples of $a_j$. Use the original target, now written
in $F$-coordinates.
\end{proof}

For $n\ge1$ put
\[
             e_F(n)=\min\{l\ge1:\ |F|^l\ge n\}
\]
with value one for infinite fields. Finite fields have an
extension of each positive degree. One way to see this for
$|F|=Q$ is to take the roots of $Z^{Q^l}-Z$ in a splitting
field. They are distinct by differentiation, closed under
addition, multiplication and inverses of nonzero elements, and
include $F$. Counting the elements gives the degree.
Thus $e_F(n)\le\max(1,\ceil{\log n})$. We use the extension
only once in a threshold of programs, even if the number of
programs is very large.

\begin{lemma}[Duality]\label{lem:dual}
A test for $g(x)$ gives a test of the same or smaller size
for $1-g(x)$ by reversing the polarities of the labels.
In particular a monotone program for $g$ gives one for
$g^*(x)=1-g(\mathbf 1-x)$ with the same size bound.
\end{lemma}
\begin{proof}
Let $V^*$ be the linear dual. Form the map
\[
 V^*\longrightarrow F^{w+1},\qquad
 \phi\longmapsto(\phi(\tau),\phi(a_1),\ldots,\phi(a_w)).
\]
In the quotient by its image take the class of $e_0$ as target
and the class of $e_j$ with the reversed label for $j\ge1$.
Acceptance means that $e_0$ agrees modulo the image with a
combination supported on the originally unavailable vectors.
This is the existence of $\phi$ with $\phi(\tau)=1$ and
$\phi(a_j)=0$ on all originally available vectors. Such a
functional exists exactly when \eqref{eq:span} fails, by
extending a basis. A zero target in the quotient means that
the complementary function is constant one. Replacing the
input by its complement reverses the polarities a second time.
\end{proof}

\subsection{Composition and threshold}

Conjunction of tests is implemented by taking their direct sum
and the sum of their targets. For disjunction one identifies
the target lines, sending each target to the same nonzero
vector, and keeps a private complementary subspace for every
test. To produce a nonzero multiple on the common line, the
combination in at least one private space must give such a
multiple with zero private component. This is exactly acceptance
by one of the tests. In particular either operation costs at
most the sum of the sizes.

The same reasoning works with specified directions in a common
space. We record the more general statement because the
coefficient of the sum of the sizes will matter later.

\begin{lemma}[Substitution]\label{lem:subst}
Suppose a nonempty list of vectors $b_i$ in a space $U$ is to be made
available according to span tests $A_i$ over $F$ on the same
input. For any target in $U$ there is a program of size at most
$\sum_i w(A_i)$ for membership in the span of the available
$b_i$. Consequently a threshold of $j$ successes among $l$
programs costs at most
\[
                    e_F(l+1)\sum_i w(A_i)
\]
for $1\le j\le l$.
\end{lemma}
\begin{proof}
First discard zero $b_i$ and simplify constant tests, quotienting
out unconditional vectors. If the projected target is zero, or all
vectors disappear, use the appropriate constant. Drop any new zero
vectors. For each other test send its target
to $b_i$ and embed a complementary subspace in a new private
summand. Use the images of all labelled vectors. In a combination
landing in $U$, the private components must vanish separately.
The resulting contributions to $U$ are precisely arbitrary
multiples of the $b_i$ of accepting tests.

For a threshold, extend scalars if necessary to obtain $l+1$
distinct elements $u_0,\ldots,u_l$. In dimension $j$ use
\[
             b_i=(1,u_i,\ldots,u_i^{j-1}),
             \qquad\text{target }b_0 .
\]
Every $j$ of the vectors are independent by the Vandermonde
determinant. Fewer than $j$ of the vectors with positive index
cannot span $b_0$, whereas any $j$ do. Apply the substitution
and return to $F$ by Lemma~\ref{lem:scalar}.
\end{proof}

A formula of AND and OR gates with positive input literals and $l$ leaves therefore gives a monotone
span program of size at most $l$ over any field. When the
formula is a tree of threshold gates one may work in one
extension containing more elements than the maximum fan-in,
and pay the field conversion once.

\subsection{The rank inequality}

Let $\calX,\calY$ index positive and negative inputs,
respectively. Repeated inputs are harmless. For a positive
literal $x_i$ write
\[
       R_i=\{x\in\calX:x_i=1\}\times\{y\in\calY:y_i=0\}.
\]
We identify indices with their input vectors in this notation.
For negative literals reverse the two bit values. For a
matrix $M$ on these lists, $M|_{R_i}$ denotes the corresponding
rectangular submatrix.

\begin{lemma}[Rank ratio {\cite{RazMatrix,Gal}}]\label{lem:ratio}
If $A$ separates two nonempty lists, then every matrix $M$ over the
program field, or an extension, satisfies
\begin{equation}\label{eq:rank}
       \rk M\le \sum_{j=1}^{w(A)}\rk(M|_{R_{\ell_j}}).
\end{equation}
\end{lemma}
\begin{proof}
For each positive $x$ choose coefficients $c_j(x)$ expressing
the target in available vectors, taking $c_j(x)=0$ if the
label is false. For each negative $y$ choose a functional
$\phi_y$ taking value one on the target and vanishing on all
available vectors. Put $a'_j(y)=\phi_y(a_j)$. Pairing gives
\[
                      1=\sum_j c_j(x)a'_j(y).
\]
Multiply by $M(x,y)$. The $j$th term on the right is a
row and column scaling of the restriction to $R_{\ell_j}$,
extended by zeros. Rank subadditivity gives \eqref{eq:rank}.
\end{proof}

The converse interpretation of the decomposition of one is
also useful. If $1=\sum_j c_j(x)a'_j(y)$ and each factor has
the indicated support in its own list, take the columns
$(a'_j(y))_{y\in\calY}$ with their given labels and target
$\mathbf 1$. Positive inputs accept by the formula. At a
negative input its own coordinate vanishes on every available
vector. This is the elementary part of the characterization
in \cite{Gal}. It explains why it suffices to use lists that
are small subsets of the full cube.

\section{An interpolation test for transversals}\label{sec:ideal}

Let $H$ be a finite $d$-uniform hypergraph on $[n]$ with $n\ge1$.
A transversal is a set meeting every edge. Write $\tau(H)$ for
its minimum size, including zero for an empty edge set. We
construct a monotone test for $\tau(H)>q$ with $q\ge0$,
taking the edge indicators of $H$ as inputs.

\subsection{Products of linear forms}

Let $L_1,\ldots,L_n$ be homogeneous linear forms in the
polynomial ring $R=F[z_0,\ldots,z_q]$. Assume that every
subfamily of at most $q+1$ forms is independent. Define
\[
        g_e=\prod_{i\in e}L_i,\qquad
        I(H)=(g_e:e\in H),\qquad
        D=(d-1)(q+1)+1.
\]
Write $R_j$ for the homogeneous component of degree $j$.
Choose a further linear form $L_*$ independent of every
subfamily of at most $q$ of the $L_i$, in the sense that its
addition preserves independence.

\begin{theorem}[Transversal criterion]\label{thm:ideal}
The following statements are equivalent.
\begin{enumerate}
\item $\tau(H)>q$.
\item $R_D\subseteq I(H)$.
\item $L_*^D\in I(H)$.
\end{enumerate}
The implication from the first assertion to the second does
not require $L_*$.
\end{theorem}

\begin{proof}
If $C$ is a transversal of size at most $q$, there is a point
of $F^{q+1}$ where $L_i=0$ for $i\in C$ and $L_*=1$.
Indeed the corresponding linear map is surjective by the
independence assumption. Each edge product vanishes at this
point. Thus the third statement implies the first, and clearly
the second implies the third.

For the remaining direction we induct on $q$. When $q=0$,
the first assertion gives an edge. Each $L_i$ is a nonzero
multiple of $z_0$ and an edge generates the space of forms of
degree $d=D$.

Suppose $q>0$ and $\tau(H)>q$. Fix an edge
$e=\{i_1,\ldots,i_d\}$. For $i\in e$ delete all edges through
$i$ to obtain $H_i$ on the other vertices. A transversal of
$H_i$ of size at most $q-1$, enlarged by $i$, would contradict
the hypothesis. Hence $\tau(H_i)>q-1$. In $R/(L_i)$ the
images of the remaining forms have the required independence
in $q$ variables. In fact a dependence among at most $q$
images would give one among at most $q+1$ of the original
forms. The image of $I(H)$ is exactly the edge product
ideal of $H_i$ there.

Induction shows that modulo $L_i$ every form of degree
$D-(d-1)$ belongs to that image. The same is true in every
larger degree, by multiplication by monomials. Consequently
for every $j\ge D-(d-1)$ one has
\begin{equation}\label{eq:extract}
          R_j\subseteq I(H)+L_iR_{j-1}.
\end{equation}
Here homogeneity allows us to keep the degree $j$ components
of all lifts.

For $P\in R_D$ apply \eqref{eq:extract} first with $i_1$,
then to the quotient of degree $D-1$ with $i_2$, and so on.
At the last step the degree before extraction is
$D-d+1$, still within the range. After $d$ steps
\[
                   P\equiv g_e Q\pmod {I(H)}
                       \qquad(Q\in R_{D-d}).
\]
Since $g_e$ is a generator, $P$ belongs to the ideal.
\end{proof}

\begin{remark}
The proof uses ordinary ideal membership and a point over $F$
in the converse. There is no passage to a radical ideal or
to the algebraic closure. In particular the degree estimate
has no characteristic restriction.
\end{remark}

\subsection{Evaluation on the moment curve}

Assume that $F$ has $n$ distinct elements $a_i$.
Take
\begin{equation}\label{eq:moment}
            P(Z)=\sum_{j=0}^q z_j Z^j,\qquad
            L_i=P(a_i),\qquad L_*=z_q .
\end{equation}
Vandermonde independence gives the hypotheses of
Theorem~\ref{thm:ideal}. For the assertion involving $L_*$,
project a relation to the first $q$ coordinates and use the
same argument. When $C$ is a transversal the point used in
the proof is given explicitly by the coefficients of
\[
                Z^{q-|C|}\prod_{i\in C}(Z-a_i).
\]
The leading coefficient is one. The hyperplane $L_i=0$ in
the induction corresponds to writing
$P(Z)=(Z-a_i)Q(Z)$. Evaluation at $a_j$ for $j\ne i$ then
changes only by the nonzero factor $a_j-a_i$ after replacing
$P$ by $Q$.

\begin{corollary}[Vectors per edge]\label{cor:trans}
Suppose the possible edges of $H$ are confined to a list
$\calL$ of $d$-sets. Over any field the function
$\mathbf 1_{\{\tau(H)>q\}}$ has a monotone span program
using at most
\begin{equation}\label{eq:edgecost}
                    \binom{dq}{q}\,e_F(n)
\end{equation}
vectors per possible edge, apart from a possible constant test.
\end{corollary}
\begin{proof}
Work first in a field large enough for \eqref{eq:moment}.
Use the coefficient space of $R_D$ and the target $z_q^D$.
For each $e\in\calL$ take all $g_e$ times monomials of degree
$D-d$. Label all these vectors by the bit for $e$. The
available span equals the homogeneous component of $I(H)$
of degree $D$. This follows by taking homogeneous parts in a
representation by the generators. The target criterion
therefore applies. There are
\[
                 \binom{q+D-d}{q}=\binom{dq}{q}
\]
monomials per edge. Lemma~\ref{lem:scalar} proves the result.
\end{proof}

\subsection{Sharpness of the homogeneous degree}

The bound $D$ is optimal for filling the entire homogeneous
component, even if the edge set is a matching. Over suitable
fields the single target in \eqref{eq:moment} also needs this
degree. These are statements about the indicated polynomial
certificate.

\begin{proposition}\label{prop:sharp}
Let $H$ consist of $q+1$ disjoint $d$-edges. Under the
independence assumption on the $L_i$, the quotient $R/I(H)$
has a nonzero component in degree $D-1$. In characteristic
zero there are choices of distinct $a_i$ in
\eqref{eq:moment} for which $z_q^{D-1}\notin I(H)$.
\end{proposition}

\begin{proof}
We prove the Hilbert series assertion without a regular
sequence criterion. Adjoin the generators $g_1,\ldots,g_{q+1}$
in edge order. For $j\le q+1$, multiplication by $g_j$ is
injective modulo the preceding generators. To see this we
maintain a filtration of
$R/(g_1,\ldots,g_{j-1})$ by graded modules whose successive
quotients are shifts of
\[
            R/(L_{i_1},\ldots,L_{i_{j-1}}),
\]
with one vertex from each preceding edge. Initially the
filtration consists of $R$. Every factor of $g_j$ is nonzero
in each of the displayed polynomial rings by independence,
so multiplication by $g_j$ is injective there and hence on
the filtered module.

After quotienting by $g_j$ the filtration has as successive
quotients the old ones modulo $g_j$. Indeed if $U\subset V$
is a filtration step, injectivity on $V/U$ implies
$g_jV\cap U=g_jU$. This gives the assertion one step at a
time, also for the induced inclusions in the full quotient.
In each polynomial ring $A$ so obtained before division by
$g_j$, write $g_j=l_1\cdots l_d$. The nested ideals
\[
          A\supset l_1 A\supset l_1l_2 A\supset\cdots
                 \supset g_j A
\]
have successive quotients equal to shifts of $A/(l_i)$,
by cancellation. Refinement supplies the next filtration,
proving the induction.

The injections just proved multiply the Hilbert series by
$1-z^d$ at each step. Thus the final series is
\[
          \frac{(1-z^d)^{q+1}}{(1-z)^{q+1}}
                   =(1+z+\cdots+z^{d-1})^{q+1}.
\]
The coefficient at degree $D-1$ is one.

For the statement about the target, first specialize all
evaluation points on edge $j$ to the same point $b_j$, with
the $q+1$ points $b_j$ distinct. In the coordinates
$w_j=P(b_j)$ the ideal is $(w_1^d,\ldots,w_{q+1}^d)$.
By Lagrange interpolation $z_q$ is a combination of all
$w_j$ with nonzero coefficients. The coefficient of
$\prod_j w_j^{d-1}$ in $z_q^{D-1}$ is nonzero in characteristic
zero by the multinomial formula. The target survives.

At this specialization the dimension in degree $D-1$ is
also one. For the matrix of generator multiples in that degree,
adjoining the target therefore gives full row rank. Some
maximal minor is a nonzero polynomial in the evaluation
points. Its product with all pairwise differences of points
is still a nonzero polynomial. Since the field is infinite it
is nonzero somewhere, by induction on the number of variables
using the univariate root bound. At this choice the points
are distinct. The first part of the proof gives codimension
one for the unaugmented matrix, so the target again survives.
If $D-1<d$ the matrix has no columns before augmentation and
the same argument applies.
\end{proof}

\begin{example}
For graphs and $q=1$ the test lives in binary cubics.
Every missing edge provides two vectors, obtained by multiplying
its quadratic by $z_0$ and by $z_1$. Two disjoint missing edges
already fill the space. A triangle of missing edges fills it
as well, although no two of its edges are disjoint. A star
of missing edges, of arbitrary size, fails the test. Evaluation
at its center supplies the common root.
\end{example}

\section{Two upper bounds for clique}\label{sec:upper}

\subsection{When few vertices may be omitted}

For a $d$-graph $x$ let $\overline x$ consist of its missing
edges. The following equivalence is valid at all thresholds.
\[
 f_{v,k,d}(x)=1
       \quad\Longleftrightarrow\quad
             \tau(\overline x)\le q .
\]
Indeed the omitted vertices of a clique meet every missing edge.
Conversely the complement of any such transversal of size at
most $q$ contains at least $k$ vertices and induces a complete
$d$-graph. Applying Corollary~\ref{cor:trans} and duality we
obtain
\begin{equation}\label{eq:large}
 S_F(E)\le \binom vd\binom{dq}q e_F(v).
\end{equation}
The program uses only positive labels even outside $E$.

For $W_F(E)$ we want a prefactor independent of $v$. A fixed
outside edge may be missing even when all variable edges are
present, so just discarding vertices outside $T$ would be
incorrect. Instead start with the fixed missing edges. If
one remains, branch on a choice of a vertex in that edge to
be put in the transversal. Delete this vertex and all incident
edges, fixed or variable, and reduce the remaining budget by
one. A branch requiring a further choice at zero budget is
discarded. Stop as soon as all fixed missing edges have been
hit.

Each remaining branch is a test with a nonnegative budget
$q'\le q$ and at most $p$ possible missing edges, all on a
subset of $T$. Isolated vertices may be dropped from that
transversal problem. There is a successful branch exactly when
the whole complement has a transversal of the allowed size.
In one direction choose each vertex from an existing
transversal. In the other direction take the union of the
chosen vertices and a transversal in the final instance.
The branching has at most $d^q$ successful leaves since its
depth is at most $q$. Disjoin the dual tests on these leaves,
simplifying constants. We obtain
\begin{equation}\label{eq:leaf}
 W_F(E)\le d^q(1+p)\binom{dq}q e_F(t+1).
\end{equation}
Here $\binom{dq'}{q'}\le\binom{dq}{q}$, for instance by
extending subsets by prescribed new elements. For $q=0$ the
binomial factor is one. Since $\binom{dq}q\le 2^{dq}$, the
logarithmic contribution of the deletion budget is $O_d(q)$.

\subsection{When few incident vertices can be used}

For $U\subseteq T$ let $x[U]$ agree with $x$ off $E$, with
the following values on $E$:
\[
                 x[U]_e=\mathbf 1_{\{e\subseteq U\}} .
\]
Writing $f=f_{v,k,d}$ we claim
\begin{equation}\label{eq:enumerate}
 f(x)=\bigvee_{\substack{U\subseteq T\\ |U|\le k}}
       \left(f(x[U])\ \land\
                  \bigwedge_{\substack{e\in E\\ e\subseteq U}}x_e
       \right).
\end{equation}
For any witnessing $k$-set $K$, take $U=K\cap T$. All edges of
$E$ required by $K$ are then present in $x[U]$, and all edges
tested in the conjunction belong to $K$. Conversely a successful
term has $x[U]\le x$ coordinatewise, and monotonicity gives
$f(x)=1$.

Put
\[
             H(t,k)=\sum_{j=0}^{\min(k,t)}\binom tj .
\]
The first test in a term of \eqref{eq:enumerate} costs at most
$S_F(\varnothing)$ by Lemma~\ref{lem:restrict}. Its surviving
labels are outside $E$, and so may have either polarity.
After fixing all edges outside $E$ this test becomes a constant.
The elementary compositions of Section~\ref{sec:algebra}
therefore give
\begin{align}
 S_F(E)&\le H(t,k)\big(S_F(\varnothing)+p\big),
       \label{eq:enumfull}\\
 W_F(E)&\le H(t,k)(1+p).
       \label{eq:enumsmall}
\end{align}

For $1\le k\le t$ the binomial theorem at $k/t$ gives
$H(t,k)\le(t/k)^k(1+k/t)^t\le(et/k)^k$.
For $t<k$ use $H(t,k)=2^t$ and
$\log(1+x)\ge x$ on $[0,1]$, by concavity. Hence
\[
                   \log H(t,k)=O(k\log(1+t/k)).
\]
In particular the bound also gives zero for the logarithm
when $t=0$.

\subsection{Combining the estimates}

We have $p\le\binom td\le(t+1)^d$. Every edge of the full
$d$-graph is relevant. Fix a $k$-set containing the edge,
isolate the outside vertices and make all the other edges
of the $k$-set present. Its last edge determines the result.
Thus $S_F(\varnothing)\ge\binom vd$. Also
$\binom vd\ge v/d$ for $v\ge d$, by counting incidences.
Consequently
\begin{align*}
 \log(1+S_F(E))&
 \le O_d\bigl(\log(1+S_F(\varnothing))+q\bigr),\\
 \log(1+S_F(E))&
 \le O_d\bigl(\log(1+S_F(\varnothing))+k\log(1+t/k)\bigr)
\end{align*}
by \eqref{eq:large} and \eqref{eq:enumfull}. These two estimates
give the upper bound of \eqref{eq:s}. In the same way
\eqref{eq:leaf} and \eqref{eq:enumsmall} give the upper bound
of \eqref{eq:w}.

\begin{remark}
The deletion argument is specific to the restriction model
in \eqref{eq:leaf}. Branching on an outside bit whose value
is unknown in the full cube would involve a different cost.
Equation \eqref{eq:large} avoids such branching entirely,
whereas \eqref{eq:enumfull} charges each outside test by the
unrestricted size.
\end{remark}

\section{Placing a constraint system on prescribed edges}
\label{sec:place}

A site has a finite nonempty list of options. Each option assigns
values to a specified set of variables. The option has one
availability bit. The predicate accepts if one can choose an
available option at every site with all assignments agreeing on
every variable they share. We call this the availability
predicate. We will use lists of assignments on exactly the same
set of variables within a site. The embedding also works if this
set depends on the option.

A restriction of $f_{v,k,d}$ realizing the predicate will have
one distinct variable edge per option, all in $E$. Every other
edge is fixed to a constant. Thus a span program on the
restriction is already a program on the option bits, after
relabelling. In particular, there is no cost for projecting
a repeated input label.

\subsection{A common construction using parts}

Partition some vertices into nonempty parts. A transversal of
the parts here means a selection of one vertex per part.
We use at most $k$ parts, padding to exactly $k$ by adding
singleton parts. Set to zero every edge with two vertices in the
same part, as well as every edge meeting an unused vertex. Unless
a further rule is specified, every edge meeting $d$ distinct parts
is present. A $k$-clique must choose exactly one vertex from each
part. Indeed any unused vertex in a $k$-set would belong to a
missing edge of that set, and any pair in the same part can be
completed to such a missing edge since $k\ge d$.

Use one part per site whose vertices represent its options.
Forbid every edge containing options from different sites with
inconsistent assignments. This enforces agreement for every
selected pair of sites: the pair can always be completed to
$d$ vertices in the selection. It remains to impose the
availability bits. We call the vertices used for this purpose
besides the option vertices \emph{anchors}. No anchor carries
an assignment. There are two forms of anchor.
\begin{itemize}
\item A fixed anchor has its own singleton part and is
therefore mandatory. Many sites may use it.
\item A site may have private companion parts, each containing
anchors available only for this site's test. These parts are
disjoint from every other part.
\end{itemize}

Each option $u$ has a designated edge $e(u)\in E$ through its
vertex. Its other vertices consist of one anchor from every
companion part of the site and a set of fixed anchors. These
fixed anchors may depend on $u$. Make $e(u)$ variable. On the
same $d$ parts forbid every other choice that keeps $u$ and
its specified fixed anchors but uses a different tuple in the
companion parts. When there are no companion parts this last
rule has no effect. Each variable edge includes exactly one
option, so neither an inconsistency rule nor the rule for
another option can override it.

\begin{lemma}\label{lem:parts}
With these choices the existence of a $k$-clique is equivalent
to acceptance by the availability predicate. If the arrangement
before padding uses $a$ parts on $n'$ vertices, it suffices that
$a\le k$ and $n'-a\le q$.
\end{lemma}
\begin{proof}
In a $k$-clique the vertex for a selected option forces its
designated tuple in its companion parts. Its fixed anchors
occur automatically. The edge of the resulting $d$-set must
be present, so the option is available. The assignment rules
give consistency. Conversely, consistent available options
determine the private anchor choices independently from site
to site. The fixed anchors are all selected, and the resulting
transversal violates no prohibition. Its only variable edges
are present. There is room for padding because
$n'+k-a\le q+k=v$.
\end{proof}

\subsection{Graphs with a linear supply of edges}

The following efficient graph construction illustrates the two
forms of anchor. It will also be used for a circuit application.

\begin{lemma}\label{lem:graphplace}
For $d=2$, suppose $h$ sites have at most $Q$ options each.
A realization exists if
\[
                  2h\le k,\qquad 8hQ\le\min(t,q).
\]
\end{lemma}
\begin{proof}
Independently mark each incident vertex as an anchor or as a
leaf with equal probability. Each has probability at least
$1/4$ of being a leaf with an anchor neighbor, by considering
one fixed neighbor. Fix a marking with at least $t/4$ such
leaves. Assign each of them to one of its anchor neighbors,
forming groups of leaves.

From a group of size $u\ge Q$ take $\floor{u/Q}$ blocks of
size $Q$. Each block can supply a site with options using the
same fixed anchor. If there are $h$ such blocks, use them.
Otherwise let $l<h$ be the number of blocks. Use all of them,
discarding the remainders in their groups. The groups used
contain fewer than $2Ql$ leaves if $l>0$, since
$u<2Q\floor{u/Q}$ for $u\ge Q$. At least $2Q(h-l)$ leaves
remain in small groups, also when $l=0$.

Collect these groups greedily until at least $Q$ leaves are
available, using fewer than $2Q$ per site. A small group
participates in at most one site. Choose one leaf per option,
discard unused leaves, and make the associated distinct anchors
a private companion part of that site. Each chosen leaf uses
its assigned anchor for the variable edge. A fixed anchor from
a large group can be the mandatory neighbor of options in
several sites.

There are at most $2h$ parts, since the fixed anchors number
at most the sites served by blocks, and at most $2hQ$ vertices.
Lemma~\ref{lem:parts} applies.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.92,font=\small]
\foreach \x/\j in {0/1,3.7/2,8.3/3}{
  \draw[sea,rounded corners=4pt,fill=sea!4] (\x-.43,-.4) rectangle (\x+2.43,.4);
  \foreach \t in {0,1,2}{
    \fill[sea] (\x+\t,0)circle(3.2pt);}
  \node at (\x+1,-.86) {site $\j$};}
\draw[ink,rounded corners=4pt] (2.46,2.12)rectangle (3.24,2.88);
\fill[ink] (2.85,2.5)circle(3.2pt);
\foreach \x in {0,1,2,3.7,4.7,5.7}
  \draw[rust,thick] (\x,.11)--(2.85,2.39);
\draw[ink,rounded corners=4pt] (7.87,2.12) rectangle (10.73,2.88);
\foreach \x in {8.3,10.3}\fill[ink](\x,2.5)circle(3.2pt);
\draw[rust,thick](8.3,.11)--(8.3,2.39);
\draw[rust,thick](9.3,.11)--(8.3,2.39);
\draw[rust,thick](10.3,.11)--(10.3,2.39);
\node[ink] at (2.85,3.35) {one fixed anchor};
\node[ink] at (9.3,3.35) {private companion part};
\end{tikzpicture}
\caption{Only the variable edges are drawn. The two sites on the
left have a common mandatory anchor. In the right site, selecting
an option determines which of two anchors must be used.}
\label{fig:anchor}
\end{figure}

\subsection{A selection lemma for tuples}

For higher uniformity an anchor becomes a tuple. For example,
a set of triples with one private leaf apiece can have any
graph on the anchor vertices as its family of remaining pairs.
Choosing all such vertices as mandatory might exceed $k$.
We use a matching or a small vertex cover repeatedly, freezing
one coordinate at a time. A polynomial loss in $Q$ is allowed
but a polynomial loss in the number $h$ of sites would change
the final estimate.

\begin{lemma}[Freezing coordinates]\label{lem:freeze}
There are $M$ distinct leaves, each assigned a tuple of length
$w$. Entries at different coordinates belong to disjoint sets,
also disjoint from the leaves. Tuples may repeat. Let
$h,Q\ge1$. If
\[
                  M\ge hQ(2(w+1)^2 Q)^w ,
\]
one can choose $hQ$ leaves and a set of coordinates $I$
with these properties.
\begin{enumerate}
\item At each coordinate of $I$ at most $h$ distinct values
occur among the chosen tuples.
\item Outside $I$ the residual tuples of the chosen leaves
are pairwise disjoint, with the empty tuple allowed.
\end{enumerate}
\end{lemma}
\begin{proof}
Keep a current list and remove coordinates that have been
frozen. Stop if none remain. Otherwise let $l$ be the number
of remaining coordinates. Form a maximal disjoint collection
of residual tuples, remembering a leaf for each. If its size
is at least $hQ$, take that many and stop. Otherwise the
union of its entries has size at most $lhQ$ and meets every
current tuple. In some one coordinate the entries from this
union occur in at least a $1/l$ fraction of all current tuples,
counting repetitions. Keep the $h$ most frequent such values,
or all of them if fewer occur. Their combined frequency
retains at least a $1/(lQ)$ fraction of those tuples, since
there were at most $lhQ$ values. Thus at least a
$1/(l^2Q)$ fraction of all leaves survives this step.
Freeze that coordinate. This takes place at most $w$ times,
so at every termination there are at least $hQ$ leaves.
The previously frozen coordinates retain their cardinality
bounds on every sublist.
\end{proof}

\begin{proposition}[Placement in fixed uniformity]\label{prop:place}
There is a constant $K_d\ge1$ such that $h$ sites with at
most $Q$ options each can be realized whenever
\begin{equation}\label{eq:place}
            dh\le k,\qquad K_d hQ^d\le\min(t,q).
\end{equation}
\end{proposition}
\begin{proof}
For each incident vertex $u$ choose an edge containing it.
Independently color each vertex by one of $0,\ldots,d-1$
uniformly. The probability that $u$ has color zero and the
other vertices of its chosen edge receive each nonzero color
once is
\[
                       \gamma_d=(d-1)!/d^d .
\]
Fix a coloring with at least $\gamma_dt$ such vertices.
They are distinct leaves, with designated edges whose other
entries form ordered tuples by color. Each of these edges
has exactly one leaf, so they are distinct.

Put $w=d-1$ and take
\[
           K_d\ge\max\{d,\ \gamma_d^{-1}(2d^2)^{d-1}\}.
\]
Apply Lemma~\ref{lem:freeze} and allocate $Q$ chosen leaves
to each site. Use one per option. For every frozen coordinate,
give the values that occur their own fixed singleton parts.
For each unfrozen coordinate, use in each site a private
part consisting of the values of that coordinate on the
options of the site. Disjointness of residual tuples and the
color classes ensure that all parts are disjoint. Each option
now has its designated edge with precisely the required
anchors.

Writing $i$ for the number of frozen coordinates, the number
of parts is at most
\[
                  h+ih+(d-1-i)h=dh .
\]
There are at most $dhQ$ vertices, since all used vertices
occur in designated edges. Apply Lemma~\ref{lem:parts} using
\eqref{eq:place}.
\end{proof}

The freezing procedure permits a site to use several fixed
anchors in the same coordinate across its options. All these
anchors occur in the final clique. Only the particular fixed
anchors designated by a selected option enter its availability
test. Other combinations of fixed anchors impose no condition
on that option. This is why a small set of frequently occurring
values can be frozen at once.

\section{Two orbits of local instances}\label{sec:instances}

We construct a single availability predicate and a family of
negative laws. Positive inputs will be consistent labellings
of arcs. On the negative side we designate one special symbol
per arc. The selected options are required to have prescribed
divergence in the special symbols. This is a local version of
a Tseitin contradiction \cite{Tseitin,PR17}.

\subsection{The graph and its copies}

Fix a nonempty finite set $\calP$ of primes with largest member
$P$. It is enough to think of $\{2,3\}$ for
Theorem~\ref{thm:main}. Put
\[
               \rho=\frac{1}{12P},\qquad
               l=\ceil{3/\rho^2}.
\]
All assertions below hold for $h$ sufficiently large depending
only on $P$.

\begin{lemma}\label{lem:exp}
There is a connected simple graph on $h$ vertices with maximum
degree at most $2l+2$, in which every two disjoint sets of at
least $\rho h$ vertices have an edge between them.
\end{lemma}
\begin{proof}
Take the undirected union of a cycle and the pairs
$\{i,\pi(i)\}$ from $l$ independent uniform permutations.
Discard loops and merge repeats. For disjoint sets $A,B$ the
probability of no image in $B$ from $A$ in one permutation
is at most $(1-|B|/h)^{|A|}$ by sampling without replacement.
This is at most $\exp(-\rho^2h)$ for sets as in the statement.
There are at most $3^h$ ordered disjoint pairs of sets, and
$3^h\exp(-l\rho^2h)<1$. The cycle ensures connectivity and
the degree bound is immediate.
\end{proof}

Fix any such graph $G$. Give each edge an orientation and
replace it by $P-1$ parallel arcs in that orientation. For the
copy indexed by $j\in[P-1]$ record the integer $j$. The
collection of all arcs is $\calD$, with $m=|\calD|$.
Each copy is a separate variable. Put
\[
                   a=(2l+2)(P-1).
\]
Each vertex is incident to at most $a$ arcs, and
$m\le ah/2$. The copy indices will be used only in the proof
of a rank estimate. They have no effect on the predicate,
or on which symbols are designated.

For $b\in\calP$ put $G_b=\Z/b\Z$. Elements of this additive
group will be used as exponents. For $z\in G_b^\calD$ let
\[
               (\partial z)_i=
             \sum_{e\text{ out of }i} z_e-
             \sum_{e\text{ into }i} z_e .
\]
The vector $\gamma\in G_b^h$ has $\gamma_i=1$ for $i<h$ and $\gamma_h=2-h$, so its entries sum to one. Since $\sum_i(\partial z)_i=0$, the simultaneous
equations $\partial z=\gamma$ have no solution.

The following property explains the parallel arcs. For fixed
$b$, assign nonzero weights
\begin{equation}\label{eq:weights}
   w_e=\begin{cases}j&\text{on copy }j\le b-1,\\
                     1&\text{on copy }j>b-1
         \end{cases}
          \quad\text{in }G_b.
\end{equation}
For an arc $e$ directed from $i$ to $j$ put
\[
                  \xi_e(u)=w_e+u_i-u_j,\qquad u\in G_b^h .
\]
If $u$ differs across an underlying edge, the frequency
$\xi_e(u)$ vanishes on at least one copy. If $u$ agrees across
that edge, none of the frequencies there vanish.

\begin{lemma}\label{lem:zeros}
Every nonconstant $u$ has a zero frequency. If
$|\supp u|=\floor{h/2}$, at least $\rho h$ of its frequencies
are zero.
\end{lemma}
\begin{proof}
The first assertion follows from connectivity. For the second,
the zero class has size at least $h/2$. Some nonzero class has
size at least $\floor{h/2}/(b-1)\ge 2\rho h$ for large $h$.
If there were fewer than $\rho h$ edges between the two
classes, remove their endpoints in the nonzero class. Two
disjoint sets of size at least $\rho h$ would remain with
no edge between them. Apply Lemma~\ref{lem:exp}. Distinct
underlying crossing edges give distinct zero frequencies.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\node[circle,draw=ink,thick,minimum size=10mm,fill=ink!6](x) at (0,0) {$0$};
\node[circle,draw=ink,thick,minimum size=10mm,fill=ink!6](y) at (6,0) {$3$};
\draw[-{Stealth},sea,thick] (x) to[bend left=43] node[above] {$1-3=3$} (y);
\draw[-{Stealth},sea,thick] (x) to[bend left=15] node[above] {$2-3=4$} (y);
\draw[-{Stealth},rust,very thick] (x) to[bend right=15] node[below] {$3-3=0$} (y);
\draw[-{Stealth},sea,thick] (x) to[bend right=43] node[below] {$4-3=1$} (y);
\end{tikzpicture}
\caption{Four copies at prime five. Vertex values give the
gradient and the arc labels show the resulting frequencies in
$\Z/5\Z$. One frequency vanishes at every crossing.}
\label{fig:arcs}
\end{figure}

\subsection{The availability predicate}

Fix an alphabet $[\lambda]$ with $\lambda\ge2$. Each vertex of
$G$ is a site. Its options are all assignments of symbols to
its incident arcs. Thus there are at most
\[
                         Q=\lambda^a
\]
options per site. An arc appears at both endpoints and its
assigned symbols there must agree. With an independent
availability bit for every option, write $g$ for the resulting
predicate.

For $x\in[\lambda]^\calD$ let $X(x)$ offer the unique option
at each site consistent with $x$. This is a minimal positive
input for $g$. Removing a single offered option leaves a site
empty. Conversely every minimal positive input is of this
form, by keeping a witnessing selection. In particular the
map $x\mapsto X(x)$ is a bijection onto the minimal positives.

For $y\in[\lambda]^\calD$ and $b\in\calP$, the negative input
$Y_b(y)$ offers the following options. At site $i$, for an
option $r$ on its incident arcs put
\[
               z_e=\mathbf 1_{\{r_e=y_e\}}
                       \quad(e\text{ incident to }i)
\]
and offer $r$ precisely when $(\partial z)_i=\gamma_i$ in
$G_b$. Only local data are needed for this equation. A
consistent selection would define a global $z$ solving all
the equations, so the input is negative.

For clarity, these definitions use arbitrary choices of
$x$ and $y$. In particular the no input is indexed by only
one symbol on each arc. The dependence on a pair of indices
is through
\begin{equation}\label{eq:eqgadget}
                 z_e(x,y)=\mathbf 1_{\{x_e=y_e\}} .
\end{equation}
The positive labelling $x$ offers a particular bit which is
absent at $Y_b(y)$ exactly when its site equation fails for
this $z$ and its local assignment is the specified one.

\subsection{Symmetries}

Let $\Gamma$ be the direct product of one symmetric group on
$[\lambda]$ per arc. It acts by permuting the option names at
both ends of each arc with the same symbol permutation. Since
agreement is preserved, this is an action on input bits
preserving $g$. For $\pi\in\Gamma$,
\[
       \pi X(x)=X(\pi x),\qquad \pi Y_b(y)=Y_b(\pi y).
\]
The first formula follows from consistency. The second follows
because equality in \eqref{eq:eqgadget} is unchanged by
simultaneously permuting the two symbols.

Consequently independent uniform symbols on the arcs induce
the uniform measure $\mu$ on one positive orbit and, for
each $b$, the uniform measure $\nu_b$ on one negative orbit.
Indeed a transitive group action sends the uniform law on
indices to the uniform law on its image, even for a map with
repetitions. Each orbit has size at most $\lambda^m$.
We do not need every $Y_b(y)$ to be maximal negative.

Once $g$ has been placed on a subcube by
Proposition~\ref{prop:place}, the group permutes the free
edge bits. It need not arise from vertex permutations of the
ambient hypergraph. The restricted predicate is exactly $g$,
which is the invariance needed in the subsequent arguments.

\section{A truncated character sum}\label{sec:rank}

Fix $b\in\calP$ and a field $F$ with $\ch F\ne b$.
Let $T_b(F)$ be the minimum monotone span size of a separator
of the two lists $X(x),Y_b(y)$ of Section~\ref{sec:instances}.
We work over an extension containing a primitive $b$th root
of unity $\omega$. Indeed $Z^b-1$ has distinct roots since
$b$ is invertible, and a root other than one has order $b$
since $b$ is prime. The field change for the lower bound
costs nothing by Lemma~\ref{lem:scalar}.

\subsection{The test matrix}

Put $r_0=\floor{h/2}$. Define the function
\begin{equation}\label{eq:P}
  P_b(z)=
   \omega^{\sum_{e\in\calD} w_e z_e}
   \sum_{\substack{u\in G_b^h\\|\supp u|\le r_0}}
        \omega^{\ip{u}{\partial z-\gamma}} .
\end{equation}
The pairing in the exponent is the standard sum of products
in $G_b$. In particular signs are taken in that group before
raising $\omega$ to the indicated power. The matrix we use is
\[
                   M(x,y)=P_b(z(x,y))
\]
with $z$ from \eqref{eq:eqgadget}. We will use two expansions
of \eqref{eq:P}. On the whole matrix it has one term with
no missing arc. On each relevant rectangle it can be written
using only terms with many missing arcs. Here an arc is
missing from a term when its frequency is zero.

\begin{lemma}[Full rank after differences]\label{lem:private}
The matrix $M$ has rank at least $(\lambda-1)^m$.
\end{lemma}
\begin{proof}
Expand the term indexed by $u$ as
\[
        \omega^{-\ip u\gamma}
            \prod_{e\in\calD}\omega^{\xi_e(u)z_e(x,y)} .
\]
The frequency for the arc from $i$ to $j$ is indeed
$w_e+u_i-u_j$ by the definition of divergence.
The zero index contributes the product with frequencies $w_e$,
all nonzero. Every other index is nonconstant because of the
support cutoff. Lemma~\ref{lem:zeros} implies that its term
is independent of at least one column symbol $y_e$.

Restrict the rows to $x\in[\lambda-1]^\calD$. In each column
coordinate take differences from the last symbol, that is,
apply the matrix with columns $e_j-e_\lambda$ for
$j\in[\lambda-1]$. Apply their tensor product on the right.
Every term independent of a column coordinate vanishes.
For the remaining term the single-coordinate difference is
\[
           \omega^{w_e\mathbf 1_{\{x_e=j\}}}
          -\omega^{w_e\mathbf 1_{\{x_e=\lambda\}}}
           =(\omega^{w_e}-1)\mathbf 1_{\{x_e=j\}}.
\]
The resulting matrix is the identity of order $(\lambda-1)^m$
times $\prod_e(\omega^{w_e}-1)$, a nonzero scalar. Taking
submatrices and differences cannot increase rank.
\end{proof}

This calculation uses no orthogonal projection or norm in the
ground field. In particular $\lambda$ can be divisible by the
characteristic. The loss of one symbol per coordinate avoids
a division by the alphabet size.

\subsection{Failure at a fixed site}

Fix a bit for option $r$ at site $i$. On the rectangle where
the positive input offers this option and the negative input
does not, $(\partial z)_i-\gamma_i\ne0$. Group the terms in
\eqref{eq:P} by all entries of $u$ except $u_i$.

If there are fewer than $r_0$ nonzero entries off $i$, all
$b$ extensions occur. Their sum vanishes on this rectangle
since
\[
             \sum_{j\in G_b}\omega^{j((\partial z)_i-\gamma_i)}
                         =0.
\]
If there are more than $r_0$ nonzero entries off $i$, there
is no term. The only survivors have exactly $r_0$ nonzero
entries and $u_i=0$. This describes the same set of terms for
the entire rectangle, which is essential when invoking rank.

\begin{lemma}[Rectangle estimate]\label{lem:rect}
For the rectangle of every positive bit,
\[
                  \rk(M|_{R})\le b^h\lambda^{m-\rho h}.
\]
\end{lemma}
\begin{proof}
There are at most $b^h$ surviving terms. By
Lemma~\ref{lem:zeros} each is independent of the row symbols
on at least $\rho h$ arcs. As a matrix before restriction
it therefore has at most $\lambda^{m-\rho h}$ distinct rows.
The same upper bound on rank holds after restricting. Add
over the survivors.
\end{proof}

We can now state the lower bound at the level of the local
predicate. It holds for a promise with two orbits only.

\begin{theorem}\label{thm:lift}
There is $\lambda_0=\lambda_0(P)$ such that for all sufficiently
large $h$ and all $\lambda\ge\lambda_0$,
\begin{equation}\label{eq:lift}
       T_b(F)\ \ge\
       \frac{(\lambda-1)^m}{b^h\lambda^{m-\rho h}}
                  \ \ge\ \lambda^{\rho h/2}
            \qquad(b\in\calP,\ \ch F\ne b).
\end{equation}
\end{theorem}
\begin{proof}
The first inequality is Lemma~\ref{lem:ratio} with
Lemmas~\ref{lem:private} and \ref{lem:rect}. Since
$(1-1/\lambda)^m\ge2^{-m}$ and $m\le ah/2$, the loss
factor is at most $(P2^{a/2})^h$. Take $\lambda_0\ge2$
large enough that $\lambda_0^{\rho/2}\ge P2^{a/2}$.
\end{proof}

\begin{remark}
For $\calP=\{2,3\}$ the two copies on each underlying edge
have weights $1,1$ modulo two and $1,-1$ modulo three.
For larger sets we use several parallel copies so the shift
of the frequency can take every nonzero value modulo the
chosen prime. Increasing the number of copies changes the
constant $a$ in the number of options. The exponent remains
linear in $h\log\lambda$ for fixed $\calP$.
\end{remark}

\subsection{Why the negative inputs can be sparse}

For comparison, one can let a negative input supply a table
$y_{e,j}\in G_b$ for every arc and symbol, and test divergence
with $z_e=y_{e,x_e}$. The character on all pairs $(e,x_e)$
with frequencies $w_e$ then occurs uniquely in row $x$.
The orthogonality relation over the table entries gives rank
$\lambda^m$, since the sums of powers of $\omega$ are zero
except at zero frequency and $b$ is invertible. The same
rectangle analysis applies. However the full space of tables
contains many orbits under symbol permutations. A program
with small average error might err systematically on the
particular orbit needed for an exact lower bound.

The law of Section~\ref{sec:instances} uses a table with
exactly one entry equal to one and all other entries zero
on each arc. Restricting the table this severely need not
preserve a rank bound for a general matrix. Here every
unwanted term in the full expansion is killed by a single
column difference in at least one factor. The surviving
rank is large enough for the same exponent. The gain from
using the smaller family is the symmetry used in
Section~\ref{sec:orbits}.

\section{Fitting both budgets}\label{sec:combine}

We now choose $h$ and $\lambda$ so the clique has room for
the parts and the prescribed free edges have enough incident
vertices. The same choice will later give the information
bounds.

\subsection{The governing scale}

Recall $q=v-k$, $s=\min\{k,t,q\}$ and
$B=\min\{q,k\log(1+t/k)\}$. Put $R=\min\{t,q\}$.
When $s>0$ define
\[
                    U=s\log(1+R/s).
\]
\begin{lemma}\label{lem:scale}
For $s>0$ we have $s\le U\le B\le 2U$.
\end{lemma}
\begin{proof}
If $R<k$, then $s=R$ and $U=R$. If $R=t$,
concavity gives $t\le k\log(1+t/k)\le t/\ln2$.
Also $q\ge t$. If $R=q\le t$, concavity at $q/k$ gives
$k\log(1+t/k)\ge q$. Both cases give the conclusion.
If $R\ge k$ then $s=k$ and $\log(1+R/k)\le R/k$,
so $U\le q$ and $U\le k\log(1+t/k)$. We have $t\le2R$:
this is immediate for $R=t$, and otherwise follows from
$t\le v=q+k$. Use $1+2x\le(1+x)^2$ for $x\ge0$ to finish.
\end{proof}

\begin{lemma}[Choice of parameters]\label{lem:param}
Fix $d$ and the prime set $\calP$. For $s$ sufficiently
large, the availability predicate of Section~\ref{sec:instances}
has a realization on a restriction with free edges in $E$
such that
\begin{equation}\label{eq:parameters}
 h=\Theta_{d,P}(s),\qquad
 h\log\lambda=\Theta_{d,P}(B),\qquad
 \lambda\ge\lambda_0(P).
\end{equation}
The number $n_0$ of free bits satisfies
\[
               n_0\le h\lambda^a,\qquad
               \log(2+n_0)=o_{d,P}(B)
\]
as $s$ tends to infinity, uniformly in $R/s$.
\end{lemma}
\begin{proof}
With $K_d$ as in Proposition~\ref{prop:place}, choose a
sufficiently large constant $C$ depending only on $d,P$.
Set
\begin{equation}\label{eq:h}
             h=\floor{s/C},\qquad
             \lambda=\floor{(R/(K_d h))^{1/(ad)}} .
\end{equation}
Take $C\ge d$ so $dh\le k$. Since $h\le s/C$, the quantity
before the floor defining $\lambda$ is at least
$(C R/(K_ds))^{1/(ad)}$. Choose $C$ so that this is at least
$2\lambda_0$ and, after division by two, at least
$(1+R/s)^{1/(ad)}$. This is possible since $R/s\ge1$.
For large $s$ we have $h\ge s/(2C)$, so
\[
 \frac{\log(1+R/s)}{ad}
 \le \log\lambda
 \le \frac{\log(2C R/(K_ds))}{ad}.
\]
Now $K_d h(\lambda^a)^d\le R$, giving the realization by
Proposition~\ref{prop:place}. The estimates follow from
Lemma~\ref{lem:scale}. Finally
$\log(2+n_0)\le 2+\log h+a\log\lambda$, which divided by
$h\log\lambda$ tends to zero uniformly since $\lambda\ge2$.
\end{proof}

In particular the orbit sizes in the construction have
logarithms at most $m\log\lambda=O_{d,P}(B)$. For every
compatible prime, the logarithm of separator size is at
least a positive constant times $B$ by
Theorem~\ref{thm:lift}. The predicate and the placement are
independent of that prime.

\subsection{The cost of relevance}

When very few sites can be used, a separate argument supplies
the factor polynomial in the incident count. It also deals
with the endpoints $k=d$ and $k=v$.

\begin{lemma}\label{lem:relevance}
There is a restriction with free bits in $E$ on which
$\Omega_d(t)$ bits are relevant.
\end{lemma}
\begin{proof}
Suppose $E\ne\varnothing$, so $t\ge d$ and $p\ge t/d$.
If $k\le v/2$ choose $l=\ceil{t/(2d)}$ distinct edges of
$E$. Their union has at most $dl$ vertices. There is room
for $k-d$ additional vertices because
$dl+k-d\le t/2+k\le v$.
On the union make just the selected edges variable, with
every other edge there missing. Include all $d$-sets inside
the enlarged set that meet the additional vertices, and
isolate the outside vertices. Any $k$-set there uses at
least $d$ vertices of the union. Thus a clique requires some
selected edge to be present. Conversely a present selected
edge together with the $k-d$ additional vertices gives a
clique. The restriction is the OR of $l$ bits.

If $k>v/2$ a uniform $k$-set contains in expectation
\[
                        p\,\frac{\binom kd}{\binom vd}
\]
members of $E$. The ratio is at least $(1/(2d))^d$:
each factor is at least $(k-d+1)/v\ge k/(dv)$.
Choose a $k$-set attaining at least the expectation. Keep
the indicated bits variable and all other edges on the
$k$-set present, isolating its complement. This gives the
AND of all the indicated bits.
\end{proof}

\subsection{Conclusion of the size theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use $\calP=\{2,3\}$. For large $s$, apply
Lemma~\ref{lem:param}. Every field has at least one compatible
prime, and a program computing the restriction separates
the corresponding lists. Thus its size is at least
$2^{\Omega_d(B)}$. Independently, Lemma~\ref{lem:relevance}
and the convention on constants give
$\log(1+W_F(E))\ge c_d\log(t+2)$ for some $c_d>0$.
Choose the restriction giving the larger of these numerical
lower bounds. The choice can be made without knowing the field.

If $s$ is bounded by the threshold in Lemma~\ref{lem:param},
then $B=O_d(\log(t+2))$. Indeed bounded $q$ gives bounded
$B$, bounded $t$ gives $B\le t/\ln2$, and bounded $k$ gives
the assertion directly. This includes $s=0$. The relevance
argument proves the desired bound also here. Passing from a
restriction with free bits in $E$ to a setting of only the
outside edges is permitted by Lemma~\ref{lem:restrict}.
This gives the lower bound of \eqref{eq:w} and the common
setting.

Finally $S_F(E)\ge W_F(E)$ by restriction and
$S_F(E)\ge S_F(\varnothing)$ by enlarging the list of
allowed labels. The maximum of two nonnegative numbers is
at least half their sum. This proves the lower bound in
\eqref{eq:s}. Both upper bounds were proved in
Section~\ref{sec:upper}.
\end{proof}

The matching and cover argument in Lemma~\ref{lem:freeze}
uses a polynomial in $Q$ whose degree depends on $d$.
The choices \eqref{eq:h} show exactly where this loss enters.
For fixed uniformity it affects the constant in front of
$B$. These estimates do not give constants independent of
a growing $d$.

\section{Extremal placements and equivalent functions}
\label{sec:profiles}

\subsection{Fixing the number of restricted edges}

For $0\le u\le v$ put
\[
          L(u)=\log(u+2)+\min\{v-k,k\log(1+u/k)\}.
\]
It is nondecreasing. To get extremal estimates at a prescribed
edge count, the only combinatorics needed after
Theorem~\ref{thm:main} are the extremal incident counts.

\begin{corollary}\label{cor:placements}
For $1\le p\le\binom vd$, set
\[
         t_-=\min\{j:\binom jd\ge p\},\qquad
         t_+=\min\{v,dp\}.
\]
Then
\begin{align*}
   \min_{|E|=p}\log(1+W_F(E))&\asymp_d L(t_-),\\
   \max_{|E|=p}\log(1+W_F(E))&\asymp_d L(t_+).
\end{align*}
The same holds for $S_F(E)$ if in $L$ one replaces
$\log(u+2)$ by $\log(1+S_F(\varnothing))$.
\end{corollary}
\begin{proof}
An edge family with fewer than $t_-$ vertices would have
fewer than $p$ possible edges. Any $p$ distinct $d$-sets on
$t_-$ vertices attain the minimum. At most $dp$ vertices
can be covered, with equality for disjoint edges when they
fit. When $dp\ge v$, take $\floor{v/d}$ disjoint edges, and
if vertices remain add an edge containing all of them, filling
it from the first edge. This uses at most $p$ edges. Add
arbitrary unused edges to reach exactly $p$. The claimed
orders now follow by monotonicity of the expressions and
the uniform constants.
\end{proof}

For fixed $d$ one has $t_-=\Theta_d(p^{1/d})$ and
$t_+=\Theta_d(\min(v,p))$. These estimates follow from
$(j/d)^d\le\binom jd\le j^d$ for $j\ge d$, with a constant
allowance at $j=d$. Replacing an incident count by a
constant multiple changes $L$ by at most a constant factor,
by concavity of $\log(1+x)$.

\begin{example}
Let $k=\floor{v/2}$ and let $d$ be fixed. As $v$ tends
to infinity, $L(u)\asymp u+1$ for $0\le u\le v$. Thus the
smallest logarithmic cost for $p$ restricted edges is of
order $p^{1/d}$ and the largest of order $\min(v,p)$.
In particular, for graphs some placement already has
superpolynomial cost as soon as $p/\log v$ tends to infinity,
while every placement does so if $p/(\log v)^2$ tends to
infinity. Both scales are optimal in view of the opposite
bounds in the corollary.
\end{example}

\subsection{Two ends of the threshold range}

For the full graph predicate the following estimates illustrate
why both upper constructions were needed. The entries are
orders of $\log(1+\msp_F)$, with $d$ fixed and all thresholds
in the indicated range.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Threshold regime & Logarithmic size\\
\midrule
$k$ fixed & $\Theta(\log v)$\\
$k\to\infty$, $k=o(v)$ & $\Theta(k\log(v/k))$\\
$k/v$ bounded away from $0,1$ & $\Theta(v)$\\
$q=o(v)$ & $\Theta(q+\log v)$\\
\bottomrule
\end{tabular}
\end{center}
For example, when $q=\floor{\log v}$, enumerating complements
of candidate cliques produces a list of length
$\binom vq=2^{\Theta((\log v)^2)}$. The homogeneous test
has polynomial cost. For $q=\floor{(\log v)^2}$ the true
size is already superpolynomial. For $k=\floor{\log v}$
the lower bound comes instead from using many options
per site. A constant alphabet with $O(k)$ sites could only
supply a lower bound exponential in $k$ through the number
of consistent labellings.

\begin{corollary}\label{cor:poly}
For any sequence with fixed $d$ and $v$ tending to infinity,
the full monotone span size is polynomial in $v$ if and only
if there is a common constant $C$ such that at every index
\[
                    k\le C \quad\text{or}\quad q\le C\log v .
\]
The alternative may depend on the index.
\end{corollary}
\begin{proof}
Sufficiency follows from \eqref{eq:full}. If the size is
polynomial and $q$ exceeds the implied constant times
$\log v$, then $k\log(1+v/k)\le C'\log v$. This first gives
$k\le C'\log v$ since the logarithm is at least one. For
all sufficiently large $v$ the logarithm is then at least
$(\log v)/2$, so $k\le 2C'$. Enlarge the constant for any
remaining indices.
\end{proof}

\subsection{Dual statements}

For a $d$-graph $H$ on $v$ vertices let
$g_{v,q,d}(H)=\mathbf 1_{\{\tau(H)>q\}}$. By the equivalence
in Section~\ref{sec:upper}, this is the monotone dual of
$f_{v,v-q,d}$. Duality of span programs preserves total size
and the list of variables on which only positive labels
are allowed when the input is complemented at the same time.
It also interchanges outside settings by bitwise complement.

\begin{corollary}\label{cor:dual}
The two estimates of Theorem~\ref{thm:main} hold, with
exactly the same minimum and maximum costs, for
$g_{v,q,d}$ with $0\le q\le v-d$ on using $k=v-q$ in
\eqref{eq:B}. The worst restriction can again be chosen
independently of the field.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:dual} in both directions, first to
the full cube and then to each pair of complementary
restrictions. The involution reverses the roles of positive
and negative inputs and preserves the allowed polarities
after complementation.
\end{proof}

In particular a general upper bound of the form
$v^{O(1)} 2^{o(q)}$ for the full transversal predicate fails
already along $v=2q$. This is a lower bound in the monotone
span model. It does not constrain algorithms allowed to
branch on the absence of a hyperedge.

\subsection{Removing the padding vertices}

For a given placement one can simplify the hard restriction
when studying just its witnesses. In Lemma~\ref{lem:parts}
let $a$ parts use $n'$ vertices before padding. With exactly
$a$ such parts and the $k-a$ mandatory vertices, every
minimal positive assignment is determined by its variable
edges alone. If $a\ge d$ and the padding is removed,
the same predicate is obtained by testing for an $a$-clique
on these $n'$ vertices, provided no active availability
test uses a padding vertex. This holds in our construction,
since the designated $d$-sets were chosen before adding the
padding. The pair inconsistency rules still work at $a\ge d$.
Any such smaller clique extends by all the padding vertices.
This observation separates the number of vertices consumed
by the hard predicate from the number used only to adjust
the threshold.

\section{A restriction with a small monotone circuit}
\label{sec:circuit}

The predicate of Section~\ref{sec:instances} was designed
to have large span size. A different application of the
placement argument starts with a function whose monotone
circuit complexity is known to be small. Here we use a quoted
lower bound of Robere, Pitassi, Rossman and Cook \cite{RPRC}.
The main theorems are independent of this application.

\subsection{Encoding a circuit without repeated variable edges}

\begin{lemma}\label{lem:circuit}
Fix $d$. Every constant-free monotone Boolean circuit with $n$ inputs and
$g$ binary gates can be realized, as a function of these
same input bits, on a restriction with free edges in $E$
provided
\[
                n+g+1\le c_d \min\{t,k,q\}
\]
for a sufficiently small constant $c_d>0$.
\end{lemma}
\begin{proof}
Give each input a site with two options guessing its value.
The option guessing zero is always available and the option
guessing one has availability equal to the corresponding input
bit. Give each gate a site whose options are the consistent
assignments to its inputs and output. Use the same variable
name for every use of a wire. There are at most four options
at a binary gate, even with repeated inputs. All these options
are always available. Add a site with a single option imposing
that the output wire equals one.

Apply Proposition~\ref{prop:place} with $Q=4$. After placement
fix all the unconditional bits to one. What remains is a
restriction with one free edge for each circuit input. Its
predicate is that the circuit accepts some guessed input
$z\le x$. Evaluation in gate order gives a consistent
assignment from such a guess, and a consistent selection
must describe that evaluation. Monotonicity makes this
equivalent to acceptance at $x$.
\end{proof}

\begin{theorem}\label{thm:circuit}
For fixed $d$ and large $s=\min\{t,k,q\}$ there is a restriction
with free bits in $E$ computable by a monotone circuit of size
$O_d(s)$, whose real monotone span size is at least
\[
                        2^{\Omega_d(s^{1/14}\log s)}.
\]
\end{theorem}
\begin{proof}
We use the lifted generation problem of
\cite[Definition II.4 and Theorem III.6]{RPRC} on a pyramid
of height $H$. With $m=\Theta(H^2)$ base vertices, each vertex
has $2m^2$ copies, and the legal generation triples supply
$N=\Theta(H^{14})$ bits. To see the order, a positive fraction
of the $m$ base vertices have two parents. Each such rule admits
$(2m^2)^3$ choices of copies. The source and final rules do
not increase the order. The cited theorem gives real monotone
span size $2^{\Omega(N^{1/14}\log N)}$. Its convention of the
all-ones target is equivalent to \eqref{eq:span} by a change
of basis sending the nonzero target to that vector.

For completeness, the monotone circuit processes the lifted
vertices in the acyclic order of the base graph. At each
copy take the OR of all its incoming rules. Each rule uses
its input bit and the condition that its antecedents have
already been generated. Use the prescribed initial source
and the final test for the target. Induction on the order
gives exactly generation, and each triple contributes at most
a constant number of binary gates including its share of the
OR. This costs $O(N)$ gates.

Choose $H=\floor{c s^{1/14}}$ for a sufficiently small
$c=c(d)>0$ so the preceding lemma applies and $N=\Theta_d(s)$.
The exact identity of functions there transfers both bounds.
\end{proof}

We next give another expression of the separation. It illustrates
the support condition in Lemma~\ref{lem:ratio}.

\subsection{A distance table with and without coordinate support}

Let $f$ be any nonconstant monotone Boolean function on $n$
bits. On positive rows $x$ and negative columns $y$ put
\[
                 D(x,y)=\sum_{i=1}^n x_i(1-y_i).
\]
A nonnegative product $u(x)v(y)$ has coordinate support if
it vanishes off a single fixed rectangle $x_i=1$, $y_i=0$.
If it is nonzero somewhere, this is equivalent to requiring
$u(x)=0$ when $x_i=0$ and $v(y)=0$ when $y_i=1$.
Consider representations
\begin{equation}\label{eq:fit}
           D(x,y)-\sigma=\sum_{j=1}^r u_j(x)v_j(y)
\end{equation}
with $\sigma>0$ and all factors nonnegative.

\begin{proposition}\label{prop:fit}
Let $W=\msp_\R(f)$. If $r_+$ is the least $r$ in
\eqref{eq:fit} with coordinate support, allowing the choice
of $\sigma$, then
\[
                         W-n\le r_+\le n+2W .
\]
Without the support condition a monotone circuit with $g$
binary gates gives \eqref{eq:fit} with $r\le n+5g$.
\end{proposition}

\begin{proof}
A supported representation gives a decomposition of the
constant matrix $\sigma$ by subtracting its products from
the $n$ coordinate terms of $D$. The signed decomposition
of one after division by $\sigma$ gives a program of size
at most $n+r$ by the converse following
Lemma~\ref{lem:ratio}.

For the other direction take a program giving
$1=\sum_j c_j(x)a'_j(y)$ as there. By reciprocal scaling
suppose $|c_j(x)|\le1$ on all rows. For a fixed label $i$
write $X=x_i$, $Y=1-y_i$, and take all sums below over
the vectors with this label. Then
\begin{align*}
 XY-\sigma\sum_j c_j a'_j
   &= X\Big(Y-\sigma\sum_j |a'_j|\Big)\\
   &\quad+\sigma\sum_j\big[
           (X-c_j)(a'_j)^++(X+c_j)(a'_j)^-\big].
\end{align*}
We use $a^+=\max(a,0)$ and $a^-=\max(-a,0)$. The first
factor in parentheses is nonnegative for all inputs for a
sufficiently small common $\sigma>0$, since $a'_j$ vanishes
when $Y=0$ and the lists are finite. The remaining products
are nonnegative by the scaling and the support of $c_j$.
All terms have coordinate support. Summing over $i$ proves
the upper estimate.

Finally, for a wire $u$ of a monotone circuit set
$\Delta_u=u(x)(1-u(y))$. At a gate with inputs $a,b$
and output $c$ one has
\[
                     \Delta_a+\Delta_b-\Delta_c\ge0,
\]
since a gate rising from zero to one requires some input to
rise. As a matrix this has at most four row types, determined
by $a(x),b(x)$. Any nonnegative matrix with four row types is
a sum of at most four nonnegative products, by taking the
indicators of the types and the corresponding rows.

Delete unused gates and label the remaining gates in
topological order $1,\ldots,g$, with the output last.
Give a gate $i$ weight $4^{-i}$ and input wires weight one.
Sum the gate inequalities with these weights. For each
nonoutput wire add its $\Delta_u$ multiplied by its weight
less the sum of weights of gates using it, with multiplicity.
This coefficient is nonnegative since
$2\sum_{j>i}4^{-j}<4^{-i}$, also for input weight $4^0$.
All internal terms cancel. The result is
$D-4^{-g}$ since the output rises on every displayed pair.
For $g=0$ use the single output input and omit its term.
The number of products is at most $4g+n+g$.
\end{proof}

Thus for Theorem~\ref{thm:circuit} there are short descriptions
of a shifted distance table once support is dropped, although
every supported description, even with its own shift, requires
exponentially many terms in $s^{1/14}\log s$. The large
lower bound is due to the requirement that each summand
name a particular differing bit.

\section{From exact separation to hard distributions}
\label{sec:minimax}

The next argument applies to any pair of nonempty finite input
sets $\calX,\calY$ separable by a monotone span program over
$F$. Write $S$ for the least possible size of such a separator
and $N=|\calX|+|\calY|$. Unless stated otherwise, all programs
in this section are monotone over this one field. We allow all
sizes, counting constants with cost one.

\subsection{A game with an asymmetric penalty}

For $\lambda'>1$ define
\begin{equation}\label{eq:game}
 V_{\lambda'}=\min_{\mu,\nu}\ 
      \max_A\frac{\mu(A)-\lambda'\nu(A)}{w(A)} .
\end{equation}
The two laws range independently over $\calX$ and $\calY$.
We use $\lambda'$ to distinguish this penalty from the
alphabet size. Define for $\delta=1-1/\lambda'$ the quantities
\begin{equation}\label{eq:K}
   L_0=\frac{4S\ln(4N)}{\delta},\qquad
   K_F(S,N,\delta)=
       \frac{4\ln(4N)}{\delta}\,
          e_F\big(\ceil{L_0}+1\big).
\end{equation}
Over an infinite field the extension factor is one.

\begin{theorem}[Cost and advantage]\label{thm:minimax}
For every $\lambda'>1$,
\begin{equation}\label{eq:value}
      \frac1S\le V_{\lambda'}\le
                    \frac{K_F(S,N,1-1/\lambda')}{S}.
\end{equation}
In particular there is one pair of laws for which, for
every program $A$,
\begin{equation}\label{eq:fixed}
      \mu(A)\le \lambda'\nu(A)
                         +K_F(S,N,1-1/\lambda')\,\frac{w(A)}S .
\end{equation}
\end{theorem}

The main point in this statement is simultaneity in the size
and the false positive rate. The factor $K_F$ is explicit,
including for small finite fields. We give the proof since
amplification at the cost of a sum of sizes is important for
this application of minimax.

\begin{proof}
An exact separator supplies $1/S$ for every pair of laws.
There are only finitely many Boolean profiles on the two
sets. Retain one minimum-cost program for each realizable
profile. Profiles with a nonpositive numerator cannot give
the maximum, and for a positive numerator minimizing the size
is optimal. Hence this finite choice suffices for
\eqref{eq:game}.

Use the finite minimax theorem \cite{vN} with payoff
\[
                (A(x)-\lambda' A(y))/w(A)
\]
to the player choosing the program. The other player's
pure choices are $(x,y)\in\calX\times\calY$. Only the two
marginals matter, so the value is exactly \eqref{eq:game}.
It follows that some probability distribution $q$ on the
retained programs has
\begin{align*}
      p&=\min_{x\in\calX}\sum_A q(A) A(x)/w(A),\\
      r&=\max_{y\in\calY}\sum_A q(A) A(y)/w(A),\\
      p-\lambda'r&=V_{\lambda'}=:V>0 .
\end{align*}

Draw independent Poisson counts $M_A$ of programs with means
$Lq(A)/w(A)$ for a positive real $L$. The expected total size
is $L$. On an input $z$ let $Z=\sum_A M_A A(z)$ be the
number of accepting copies. Its exponential moment is
\[
  \E\exp(tZ)=\exp\left((e^t-1)
                    L\sum_A q(A) A(z)/w(A)\right)
\]
by independence and summation of the exponential series.
Put $a=\ln\lambda'$ and choose a real threshold $u$ by
\[
                 au=\frac L2\big(\delta p+(\lambda'-1)r\big).
\]
Accept if $Z\ge u$. On a positive input Markov's inequality
for $\exp(-aZ)$ bounds the error by
$\exp(au-L\delta p)$. On a negative input the same inequality
for $\exp(aZ)$ gives $\exp(-au+L(\lambda'-1)r)$.
Both bounds equal
\[
        \exp\big(-L\delta V/2\big)
\]
since $\delta\lambda'=\lambda'-1$. Take
$L=2\ln(4N)/(\delta V)$. The probability that at least one listed input
is misclassified is at most $1/4$ after a union bound over
both lists. With probability at least $1/2$ the total size
is at most $2L$. Fix a realization with both properties,
so all answers on the two lists are correct.

The number $l$ of chosen copies is at most their total size.
Both answers occur, so $1\le\ceil u\le l$.
Lemma~\ref{lem:subst} gives a separator of size at most
$2L e_F(\ceil{2L}+1)$. Thus
\[
                  S\le\frac{4\ln(4N)}{\delta V}
                           e_F(\ceil{L_0}+1)
\]
because $V\ge1/S$. This proves the upper bound. Existence of
a minimizing pair follows from compactness and the finite
profile reduction.
\end{proof}

\subsection{Boundary inputs of a total function}

If $f$ is a nonconstant monotone function on $n$ bits, let
$\calX$ contain its minimal positive inputs and $\calY$ its
maximal negative inputs. Every positive dominates some member
of $\calX$ and every negative is dominated by some member of
$\calY$. A monotone program separating these sets therefore
computes the full function. We have
\begin{equation}\label{eq:boundary}
               N\le2^n,\qquad S\le n2^n.
\end{equation}
The second bound follows by disjoining the conjunctions of
one bits of minimal positives. In particular, for
$\lambda'=2$ the cost factor in \eqref{eq:fixed} is
$O(n+1)$ for infinite fields and $O((n+1)^2)$ uniformly over
all fields.

\begin{corollary}\label{cor:boundary}
For every nonconstant monotone function on $n$ bits and every
field there is a pair of boundary laws with
\[
           \mu(A)\le2\nu(A)+ C(n+1)^2
                            w(A)/\msp_F(f)
\]
for all monotone programs over that field. If $F$ is infinite
one may use $C(n+1)$ in place of $C(n+1)^2$. Here $C$ is
absolute.
\end{corollary}

The boundary reduction concerns total functions. For a partial
problem the sets in \eqref{eq:game} can be much smaller, and
one may use their actual cardinalities. That saving will be
useful for the local instances, whose input length can be
much larger than the logarithm of either orbit.

\subsection{The cost of using both polarities}

The game proof itself uses neither monotonicity nor any
particular geometric property of the lists. If some variables
permit negative labels, substitution still uses only allowed
labels. Thus Theorem~\ref{thm:minimax} holds unchanged for
the mixed model on two prescribed lists. In this case a
separator of boundary inputs need not compute the total
function. For a statement involving the full cost $S_F(E)$
one can simply use the full positive and negative sets.
The logarithm of their combined size is $\binom vd$.
This gives a price for obtaining hard distributions on the
whole predicate. The explicit distributions below avoid this
dependence on $v$ by fixing the other variables.

\section{Symmetry and the testing laws}\label{sec:orbits}

The laws in Theorem~\ref{thm:minimax} may depend on the field,
the penalty and all the program profiles. In the presence of
two transitive actions they can be specified without any of
these data. We first give a general symmetry lemma.

\subsection{An invariant game}

Suppose a finite group $\Gamma$ permutes the input coordinates,
preserves the two lists $\calX,\calY$, and acts transitively on
each. Suppose also that the set of allowed labels is invariant.
The uniform laws on the two lists are denoted by $\mu,\nu$.

\begin{lemma}\label{lem:orbits}
The uniform laws are optimal in \eqref{eq:game}
simultaneously for all penalties $\lambda'>1$ and all fields.
\end{lemma}
\begin{proof}
The maximum in \eqref{eq:game} is a convex function of the
pair of laws, since it is a maximum of linear functions.
It is invariant under applying a common group element to
both laws, by relabelling programs at no cost. Average any
minimizing pair over this common action. Convexity gives
another minimizing pair and transitivity makes both marginals
uniform.
\end{proof}

There is no need for transitivity on ordered pairs of inputs.
The test against a fresh negative depends only on its marginal
law.

\begin{corollary}\label{cor:orbitvalue}
Under these assumptions put $S$ equal to the minimum separator
size and $N=|\calX|+|\calY|$. With $0<\eps\le1$ one has
\begin{align}
  \mu(A)&\le (1+\eps)\nu(A)\nonumber\\
  &\quad+
     \frac{8\ln(4N)}{\eps S}
       e_F\left(\ceil{\frac{8S\ln(4N)}{\eps}}+1\right)w(A).
                         \label{eq:orbitvalue}
\end{align}
\end{corollary}
\begin{proof}
Take $\lambda'=1+\eps$, so $1-1/\lambda'\ge\eps/2$.
Use Lemma~\ref{lem:orbits} and \eqref{eq:fixed}.
\end{proof}

For example, an advantage $\mu(A)-\nu(A)\ge\eta>0$
requires
\[
 w(A)\ge
 \frac{\eta^2 S}
 {32\ln(4N)\,e_F\big(\ceil{16S\ln(4N)/\eta}+1\big)}
\]
by using $\eps=\eta/2$ and $\nu(A)\le1$. The estimate is
especially useful when $\log S$ and $\log N$ have the same
order.

\subsection{Proof of the distribution theorem}

\begin{proof}[Proof of Theorem~\ref{thm:tests}]
Use the first $J$ primes and the placement of
Lemma~\ref{lem:param}. Take the laws from
Section~\ref{sec:instances} on the free bits and transport
them to the restriction. No extension of the law to a
larger subcube is needed. Minimality of every positive
and the orbit statements were proved in that section.
For a compatible field and prime, the separator size
$S=T_b(F)$ and the sum $N$ of the cardinalities satisfy
\begin{equation}\label{eq:SandN}
          2^{a_1 B}\le S\le2^{a_2 B},\qquad
                        N\le2^{a_2 B}
\end{equation}
for some positive $a_1,a_2$ depending only on $d,J$.
The lower bound follows from \eqref{eq:lift} and
\eqref{eq:parameters}. The positive orbit has $\lambda^m$
members and the negative orbit has at most this many.
Disjoining one conjunction of $h$ option bits for each
positive labelling gives a program of size $h\lambda^m$,
proving the other bounds. This last program even computes
the full predicate of the restriction.

Apply \eqref{eq:orbitvalue} with $\eps=2^{-a_1 B/3}$.
By \eqref{eq:SandN} the extension factor there is
$O_{d,J}(B+1)$ for every field. Thus
\[
         \mu(A)-\nu_b(A)
          \le 2^{-a_1 B/3}
           + O_{d,J}\big((B+1)^2 2^{-2a_1 B/3}\big)w(A).
\]
As $w(A)\ge1$ and $B\ge s$, this is at most $2^{-cB}w(A)$
for large $s$ and some $c>0$ depending only on $d,J$.
The estimate holds for every compatible pair of field and
prime on this one restriction.
\end{proof}

If one prefers to sample maximal negatives, start from
$\nu_b$ and enlarge each sample to a maximal negative by any
rule. Monotonicity can only increase the right side of
\eqref{eq:adv}. Such an enlargement need not give a single
orbit. We keep the original laws for the characteristic
comparison.

\subsection{Randomized tests and full-cube inputs}

A randomized test independent of the tested input can use
arbitrary mixtures of the programs in \eqref{eq:adv}.
Averaging the inequality replaces $w(A)$ by expected size.
Consequently for equal prior probabilities of the two laws
and compatible fields, a rule using such a program to
declare positives has probability of a correct answer at most
\[
                  \frac12 + 2^{-cB-1}\E w(A).
\]
The rule here declares positive on acceptance. The comparison
is directional, as is the lower-bound rectangle in
Lemma~\ref{lem:ratio}.

The laws can also be viewed as full input laws by inserting
the fixed edge values. If a program on the full cube uses
only positive labels on $E$, Lemma~\ref{lem:restrict}
projects it to a monotone program on the free bits with
the same answers on the lists. In fact its cost there is at
most the number of vectors labelled by the free edges, except
when the projection is constant. A constant has nonpositive
advantage. Thus we have the following localized statement.

\begin{corollary}\label{cor:local}
Let $U\subseteq E$ be the free edge set from
Theorem~\ref{thm:tests}. For every full-cube program $A$
having only positive labels on $U$, over a field of
characteristic different from $b$,
\[
             \mu(A)-\nu_b(A)\le 2^{-cB} w_U(A),
\]
where $w_U(A)$ counts only vectors labelled on $U$.
The other variables may use either polarity and arbitrarily
many vectors.
\end{corollary}

The free set is fixed before the program is chosen. In
particular adding arbitrarily many vectors on fixed bits
cannot buy an advantage on these laws. This form permits
summing lower bounds across disjoint restrictions, as we
do below.

\subsection{Disjoint groups of restricted edges}

Let $E_1,\ldots,E_l$ be disjoint subsets of $E$. The
incident vertex sets may overlap. For each set write $t_i$,
$s_i$ and $B_i$ for its parameters in \eqref{eq:B} and
\eqref{eq:smin} with the same $v,k,d$. Use two primes and
suppose all $s_i$ exceed the common threshold. In a fixed
field choose a compatible prime $b$. Give each group its
own laws $\mu_i,\nu_{i,b}$, with the corresponding outside
settings inserted. For any program obeying the label
restriction on $E$ we have
\begin{equation}\label{eq:sum}
       \sum_{i=1}^l 2^{c B_i}
             \big(\mu_i(A)-\nu_{i,b}(A)\big)^+
                                   \le w(A).
\end{equation}
Indeed the local counts in Corollary~\ref{cor:local} are on
disjoint lists of labels. In particular an exact program costs
at least $\sum_i2^{cB_i}$ vectors. Each summand is charged
to its own prescribed part of the input. For an input-independent
random program the expected lower bound also holds with the
positive parts outside the expectations, by convexity.

As a consequence, take a mixture of the $\mu_i$ with weights
proportional to $2^{cB_i}$ and the same mixture of the
$\nu_{i,b}$. The advantage on these two mixtures is at most
$w(A)/\sum_i2^{cB_i}$. The common ambient predicate is
important for this last assertion. The restrictions need
not agree where their fixed bits overlap, because testing
uses only one of them at a time.

\section{The cost of mixing characteristics}
\label{sec:exception}

The missing prime in \eqref{eq:adv} is necessary. We give
a program over that characteristic, then optimize the
tradeoff for an arbitrary prior on the primes.

\subsection{A program for the exceptional prime}

Keep the notation of Section~\ref{sec:instances}. Let
$e$ be an arc and let $\varepsilon_{i,e}$ equal $1$ if it
points out of $i$, $-1$ if it points into $i$, and zero
otherwise. Work in a space with one basis vector $u_i$ per
site and one $v_{e,j}$ per arc and alphabet symbol. Use the
target and the option vectors
\begin{equation}\label{eq:lin}
       \tau=\sum_{i=1}^h u_i,\qquad
       a_{i,r}=u_i+
           \sum_{e\text{ incident to }i}\varepsilon_{i,e}v_{e,r_e},
\end{equation}
where $r$ is the local assignment of the option. The label
of $a_{i,r}$ is its availability bit. The program has size
$n_0$ over every field.

\begin{proposition}\label{prop:exception}
The program \eqref{eq:lin} accepts every positive input
of $g$ over every field. If $\ch F=b\in\calP$ it rejects
every member of the orbit of $Y_b$.
\end{proposition}
\begin{proof}
A consistent selection of available options gives $\tau$ by
summing their vectors. The contributions to every
$v_{e,j}$ cancel across the two endpoints.

In characteristic $b$ identify $G_b$ with the prime subfield.
On a given $Y_b(y)$ define a functional by
\[
               u_i\longmapsto-\gamma_i,\qquad
               v_{e,j}\longmapsto\mathbf 1_{\{j=y_e\}} .
\]
The value on an available vector is the left side of the
local divergence equation minus its right side, hence zero.
The value on $\tau$ is $-1$. This gives rejection.
\end{proof}

The same formula for the vectors is used for all primes, but
the cancellation in the functional depends on which congruence
the negative test imposes. A conjunction of $J$ Boolean answers
from this construction, using the $J$ different characteristics,
separates the positive orbit from the union of the negative
orbits at total vector cost $Jn_0$. This is a combination of
different fields at the level of Boolean outputs. Ordinary
span program composition in Lemma~\ref{lem:subst} requires
one field. By \eqref{eq:lift} a single program in any field
for the same union has size exponential in $B$.

\subsection{The limiting false positive rate}

Let $(\pi_b:b\in\calP)$ be a probability vector, and write
\[
         \nu_\pi=\sum_b \pi_b\nu_b,\qquad
         \pi_{\max}=\max_b\pi_b,\qquad
         \zeta=1-\pi_{\max}.
\]
For a fixed field $F$ put $\pi(F)=\pi_b$ if $\ch F=b\in\calP$,
and zero otherwise. Multiplying \eqref{eq:adv} by $\pi_b$
and summing only over compatible primes gives
\begin{equation}\label{eq:weighted}
        \nu_\pi(A)\ge
        (1-\pi(F))\big(\mu(A)-2^{-cB}w(A)\big).
\end{equation}
In particular, for a uniform prior this proves
\eqref{eq:mix}: at least a fraction $(J-1)/J$ of the
mass is compatible, and a negative lower bound can always
be replaced by zero.

Here is the full consequence for randomized testing. Choose
one program independently of the tested input, allowing its
field to be part of the choice. The true and false positive
rates are the averages of $\mu(A)$ and $\nu_\pi(A)$.

\begin{theorem}\label{thm:roc}
Under an expected size cap $W\ge n_0$, the infimum $\beta_*$
of false positive rates with true positive rate at least
$\alpha\in[0,1]$ satisfies
\begin{equation}\label{eq:roc}
        \zeta\max\{0,\alpha-2^{-cB}W\}
                   \le\beta_*\le \zeta\alpha .
\end{equation}
If a single field $F$ is required, the same estimates hold
with $1-\pi(F)$ in place of $\zeta$. The convergence to
these linear bounds is uniform in the prior and in $\alpha$
whenever $n_0\le W\le 2^{cB/2}$ and $s\to\infty$.
\end{theorem}
\begin{proof}
For any program, \eqref{eq:weighted} and nonnegativity give
$\nu_\pi(A)\ge\zeta(\mu(A)-2^{-cB}w(A))$. Average and use
the budgets. For the upper bound choose a characteristic
achieving $\pi_{\max}$ and use \eqref{eq:lin} with probability
$\alpha$, rejecting unconditionally otherwise. The program
accepts the whole positive orbit and rejects the negative
orbit of that prime. The same proof works at a prescribed
characteristic. If it is outside $\calP$ one may accept
unconditionally with probability $\alpha$ instead. The
available interval of sizes is nonempty for all large $s$
by Lemma~\ref{lem:param}, and the stated error tends to zero.
\end{proof}

For the uniform prior, take $\alpha=1$.
By Lemma~\ref{lem:param}, $n_0=2^{o(B)}$. No coefficient
less than $J/(J-1)$ can replace the coefficient in
\eqref{eq:mix} for all fields and all large $s$ with any
error term tending to zero on the size-$n_0$ programs.
This proves the optimality claimed in the introduction.
For a prior supported on just one prime the exceptional
program can attain zero false positives, as
\eqref{eq:roc} also records.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=8cm,y=5cm,font=\small]
\draw[ink,->] (0,0)--(1.1,0) node[right]{$\alpha$};
\draw[ink,->] (0,0)--(0,1.14) node[above]{$\beta$};
\draw[ink!30,dashed] (0,1)--(1,1)--(1,0);
\draw[ink,very thick] (0,0)--(1,1);
\draw[sea,very thick] (0,0)--(1,.75);
\draw[rust,very thick] (0,0)--(1,.5);
\node[anchor=west,ink] at (1,1) {$\pi(F)=0$};
\node[anchor=west,sea] at (1,.75) {$J=4$};
\node[anchor=west,rust] at (1,.5) {$J=2$};
\draw[ink] (1,.02)--(1,-.02)node[below]{$1$};
\draw[ink] (.012,1)--(-.012,1)node[left]{$1$};
\end{tikzpicture}
\caption{Least false positive rate at a required true positive
rate in the limit of Theorem~\ref{thm:roc}. The lower two lines
use a uniform prior on $J$ primes and allow the choice of field.}
\label{fig:roc}
\end{figure}

\subsection{Dependence on the number of primes}

Taking $J$ large but fixed makes $J/(J-1)$ as close to one
as desired. Both the degree of the graph in
Lemma~\ref{lem:exp} and the number of copies per edge depend
on the largest prime. Thus the constant in the exponential
saving in \eqref{eq:adv} is not asserted to be independent
of $J$. The theorem permits choosing the loss first, then
the size threshold for the family of instances. For a fixed
field one compatible test gives coefficient one directly,
with $J=2$ sufficient for the entire construction.

\section{Information in a choice of tests}\label{sec:selection}

Let $\mu$ be a probability law on a finite set $\calX$ of
positive inputs. A selector is a conditional law of a tuple
of programs $C=(A_1,\ldots,A_L)$ given the input tuple
$Z^L=(Z_1,\ldots,Z_L)$. It may use all entries of the tuple
to choose each program. Its performance is summarized by
\begin{equation}\label{eq:budgets}
 \begin{split}
   \alpha&=L^{-1}\sum_i\Pr[A_i(Z_i)=1],\\
   \beta&=L^{-1}\sum_i \E\nu(A_i),\\
   W&=L^{-1}\sum_i \E w(A_i),
 \end{split}
\end{equation}
where $\nu$ is the law of a negative input, independent of
the selection. We assume that the allowed programs obey
\begin{equation}\label{eq:line}
                    \mu(A)\le b_0\nu(A)+\kappa w(A)
\end{equation}
for fixed $b_0,\kappa\ge0$.

\subsection{Information conventions}

We measure information in bits. For laws $p,q$ on a finite
set write
\[
   D(p\Vert q)=\sum_{j:p_j>0}p_j\log(p_j/q_j)
\]
with value infinity if any such $q_j=0$. The mutual
information $I(X;Y)$ is the relative entropy of the joint
law from the product of the marginals. Entropy is
$H(p)=-\sum_{j:p_j>0}p_j\log p_j$.
Write $d(a\Vert b)$ for the relative entropy of the
two Bernoulli laws, and put
\begin{equation}\label{eq:dplus}
 d_+(a\Vert b)=
 \begin{cases}
    d(a\Vert b),&a>b,\\
    0,&a\le b.
 \end{cases}
\end{equation}
The same support conventions apply at the endpoints.

Only finite profiles are needed for lower bounds on the
information carried by programs. Replace each program by
its answers on the finite input domain, discarding all other
details. The acceptance probabilities are unchanged.
The coefficient of the size in \eqref{eq:line} can still
be averaged over the original program law. Discarding details
cannot increase information. For an upper bound we choose
one fixed representative for each output we use, so there
is no issue of encoding the field elements. For minima under
cost caps one may always replace a realized Boolean profile
by a least-size representative in the permitted class. The
range of costs consists of positive integers and there are
only finitely many profiles. This observation also justifies
using a minimum when fields may vary.

We recall the elementary facts used below \cite{CT}.
The log-sum inequality
\[
 \sum_j p_j\log(p_j/q_j)\ge
        \Big(\sum_jp_j\Big)\log\!\frac{\sum_jp_j}{\sum_jq_j}
\]
follows by convexity of $t\log t$ with weights proportional
to $q_j$, with zero cases by convention. Applied to cells
of a partition it proves data processing for a deterministic
map. Applied separately at each outcome of a mixture it
proves joint convexity of relative entropy. In particular
relative entropy is nonnegative. Expanding the definitions
gives $I(X;Y)=H(X)-H(X\mid Y)$ and the chain rule for
entropy. Conditioning reduces entropy by nonnegativity of
conditional mutual information, which is an average of
relative entropies.

\subsection{A direct sum for adaptive selection}

\begin{lemma}\label{lem:information}
Suppose $Z_1,\ldots,Z_L$ are independent with law $\mu$.
Under \eqref{eq:line} every selector satisfies
\begin{equation}\label{eq:information}
         I(Z^L;C)\ge L\,d_+\big(\alpha\Vert p\big),
                \qquad p=\min(1,b_0\beta+\kappa W).
\end{equation}
\end{lemma}
\begin{proof}
After reducing to finite profiles if needed, independence
and the entropy chain rule give
\begin{align*}
 I(Z^L;C)
    &=\sum_i H(Z_i)-\sum_i H(Z_i\mid Z_1,\ldots,Z_{i-1},C)\\
    &\ge \sum_i I(Z_i;A_i).
\end{align*}
Apply the map testing whether $A_i$ accepts $Z_i$ to the
joint law of $(Z_i,A_i)$ and to the product of its marginals.
Its two success probabilities are $\alpha_i=\Pr[A_i(Z_i)=1]$
and $p_i=\E\mu(A_i)$ respectively. Data processing gives
$I(Z_i;A_i)\ge d(\alpha_i\Vert p_i)$. Joint convexity gives
\[
        I(Z^L;C)\ge L\, d\left(\alpha\,
                     \Big\Vert\, L^{-1}\sum_i p_i\right).
\]
The second argument is at most $p$ by \eqref{eq:line}.
For a fixed first argument, binary relative entropy is
decreasing in the second up to equality. This follows by
differentiation, with endpoint cases by continuity or the
support conventions. This proves \eqref{eq:information}.
\end{proof}

For later use, for any $a,p\in[0,1]$ with $p>0$,
\begin{equation}\label{eq:loglower}
                    d_+(a\Vert p)\ge a\log(1/p)-1 .
\end{equation}
For $a>p$ this follows by subtracting the binary entropy,
at most one, and dropping the nonnegative term
$(1-a)\log(1/(1-p))$. For $a\le p$ use
$a\log(1/p)\le p\log(1/p)\le1$.

\begin{remark}
When a public random variable $R$ independent of the input
tuple is available, include it in the output. Then
$I(Z^L;C,R)=I(Z^L;C\mid R)$, so the same argument charges
information conditional on that variable. Describing the
choices with a deterministic list of $M$ possible outputs
costs at most $\log M$ bits of information, since entropy
is maximized by the uniform law.
\end{remark}

\subsection{Polynomial size characterized by selection}

Call a test sound if it rejects every negative input of the
total function. The following result holds even if the field
varies with the input length, with one field prescribed at
each length.

\begin{theorem}\label{thm:polyselector}
Let $f_n$ be nonconstant monotone functions on $n$ bits, and
$F_n$ arbitrary fields. The following are equivalent.
\begin{enumerate}
\item The monotone span sizes of $f_n$ over $F_n$ are
polynomially bounded.
\item For every prior on the minimal positive inputs of
$f_n$ there is a selector of sound monotone programs over
$F_n$, with polynomial expected size, success at least $1/2$
and mutual information $O(\log(n+2))$.
\end{enumerate}
All bounds in the second assertion are uniform in the prior.
\end{theorem}
\begin{proof}
An exact program is an input-independent choice with zero
information. Conversely take the hard positive prior in
Corollary~\ref{cor:boundary}. Apply
Lemma~\ref{lem:information} with $L=1$ and $\beta=0$.
With $S=\msp_{F_n}(f_n)$, \eqref{eq:loglower} gives
\[
         I(Z;A)\ge\frac12\log\!
             \left(\frac{S}{C(n+1)^2\E w(A)}\right)-1 .
\]
If the expression in parentheses is less than one the
bound is automatic. Otherwise the displayed estimate and
the assumed bounds imply a common polynomial upper bound
on $S$.
\end{proof}

This characterization uses the guarantee for every prior
only through one hard prior per length. The forward direction
gives a single choice working for all priors. In the converse
the selected programs need not come from a fixed list of
polynomial size, and large programs may occur with small
probability.

\subsection{The restriction with a small circuit revisited}

Theorem~\ref{thm:circuit} supplies another use of the same
argument. On the indicated restriction put
$D_s=s^{1/14}\log s$. For suitable boundary laws, a selector
of real monotone programs with mean size at most $2^{cD_s}$,
mean false positive probability at most $2^{-cD_s}$ and
mean success at least $1/2$ must reveal $\Omega_d(LD_s)$
bits for $L$ independent positive inputs. Indeed the number
of free bits is $O_d(s)$, so the prefactor in
Corollary~\ref{cor:boundary} is polynomial in $s$.
Choose $c>0$ less than one third of the lower-bound constant
in Theorem~\ref{thm:circuit}. The parameter $p$ in
\eqref{eq:information} is then $2^{-\Omega_d(D_s)}$.
A rule allowed to choose monotone circuits can use the fixed
linear-size exact circuit, revealing zero bits under the
same laws. This comparison uses the same restriction for
both types of test.

\section{Information at every error scale}\label{sec:allrates}

We return to the explicit orbits with $\calP=\{2,3\}$ and
$\nu=(\nu_2+\nu_3)/2$. Write $c$ for the constant of
Theorem~\ref{thm:tests} in this case. We first prove the
statement in the introduction and then give estimates at
larger and smaller error budgets.

\subsection{Exponential budgets}

\begin{proof}[Proof of Theorem~\ref{thm:info}]
Use \eqref{eq:mix} with $b_0=2$ and $\kappa=2^{-cB}$.
For $0<c_0\le c/3$ the parameter $p$ in
Lemma~\ref{lem:information} is at most
\[
                  2^{1-c_0B}+2^{-(c-c_0)B}
                      \le 3\cdot2^{-c_0B}.
\]
Equation \eqref{eq:loglower} gives $\Omega_d(LB)$ bits
for large $s$. The use of a mixture allows the field of
each chosen program to depend even on the entire tuple.

For the upper bound, each positive offers one option at
each site. Return the conjunction of these $h$ option bits.
This is sound, since the chosen options are globally
consistent. It accepts the observed input and uses $h$
vectors over any field. Its description can be given by
the arc labelling, so there are at most $\lambda^m$ choices.
The information about the tuple is at most
$Lm\log\lambda=O_d(LB)$, and $h=O_d(s)\le 2^{c_0B}$
for all sufficiently large $s$.
\end{proof}

The lower bound remains true for any fixed positive expected
success fraction in place of one half, by
\eqref{eq:loglower}. At zero false positives it can also
be applied to a sound selector without specifying an
evaluation rule outside the negative orbit.

\subsection{An intermediate family of tests}

An exact certificate for the whole predicate costs a local
option per site. To spend less information one can give
partial information about the symbols at a few sites.
The choice of a charge equal to one at every site except
possibly the last will now be useful.

\begin{lemma}[Partial descriptions]\label{lem:partial}
For every $0<\beta\le1/8$ and sufficiently large $s$ there
is a deterministic selection rule on a single positive
input, from a list of at most
\[
                   2^{O_d(\min\{B,\log(1/\beta)\})}
\]
programs. Each program has size at most $h\lambda^a$ and
false positive probability at most $\beta$ on each of the
two negative laws. The selected test always accepts the
observed positive. The tests are monotone over any field.
\end{lemma}

\begin{proof}
Say that a site is ordinary when its index is less than
$h$. Among the ordinary sites there is an independent
set of size at least $(h-1)/(2l+3)$ in the underlying
graph of Lemma~\ref{lem:exp}, by successively choosing one
vertex and removing its neighbors. The incident arc sets
of these sites are pairwise disjoint. Fix such an ordered
list of $H$ sites. We use the choice of $\lambda_0$ in
Theorem~\ref{thm:lift}, enlarged at the outset if necessary so that
\[
     \lambda\ge\max(4,a^2,4a),\qquad
      \log(\lambda/a)\ge\tfrac12\log\lambda.
\]
Enlargement changes only fixed constants.

Consider one ordinary site and a tuple of nonempty symbol
subsets $(U_e)$ on its incident arcs. Form the OR of every
option in $\prod_e U_e$. The test accepts the observed
positive if its symbols there belong to the corresponding
sets. Under either negative law, this OR cannot accept
unless $y_e\in U_e$ for at least one incident arc. Indeed
if none of these memberships holds then every candidate
option has divergence zero, whereas the site's charge is
one. Consequently
\begin{equation}\label{eq:partial}
             \nu_b(\text{this OR})\le
                         \sum_e |U_e|/\lambda .
\end{equation}
In particular an exact option has acceptance probability
at most $a/\lambda$. On disjoint sites these OR events are
independent under each negative law, by the independent
symbols defining $y$.

Put $u=\log(1/\beta)$ and $v_0=\log(\lambda/a)$.
For $u\ge Hv_0$ use the full conjunction from the preceding
proof. Indeed $Hv_0=\Omega_d(B)$ by
\eqref{eq:parameters}, so the description bound $O_d(B)$
is permitted. Assume henceforth $u< Hv_0$ and write
\[
                      u=jv_0+r,\qquad
                 j=\floor{u/v_0},\quad 0\le r<v_0 .
\]
Use exact options on the first $j$ selected sites. Their
conjunction has probability at most $2^{-jv_0}$, and the
number of bits needed to name these options is at most
$ja\log\lambda$ on the logarithmic scale. This is at most
$2au$.

If $r>0$ use one further selected site. On every incident
arc partition the alphabet in advance into consecutive
blocks of size at most
\[
                      D=\floor{\lambda 2^{-r}/a}.
\]
This is at least one and at least $\lambda 2^{-r}/(2a)$,
since $r<v_0$. Use the block containing the observed
symbol. The OR of its allowed tuples has probability at
most $2^{-r}$ by \eqref{eq:partial}, and the number of
possible blocks per arc is at most $1+2a\,2^r$.
Naming these blocks requires a further
$O_d(1+r)$ bits on the logarithmic scale.
If $r=0$ omit this site.

Conjoin the selected tests. The number of vectors is at
most $h\lambda^a$, by the sum cost of OR and AND.
Independence gives the required bound on each negative
law. The total logarithm of the number of descriptions
is $O_d(u)$ since $u\ge3$, and also $O_d(B)$ since
$u< Hv_0=O_d(B)$. The choices of blocks and sites were
fixed before observing the symbols except for the listed
block names and exact options.
\end{proof}

This construction uses a list of variable programs on just
the availability bits. The symbols of a positive input are
read from its unique option at each site. Thus the rule is
a function of the observed input even if it is initially
presented as the full ambient hypergraph.

\subsection{The rate as a function of the budget}

\begin{theorem}\label{thm:allrates}
Fix $0<c_1<c$ and impose the expected size cap $2^{c_1B}$.
For sufficiently large $s$ and every $0\le\beta\le1/8$,
the least mutual information for a selector of expected
success at least $1/2$ and mean false positive probability
at most $\beta$ is
\begin{equation}\label{eq:allrates}
                \Theta_{d,c_1}\big(L\min\{B,\log(1/\beta)\}\big)
\end{equation}
with $\log(1/0)=+\infty$. The upper bound uses individual
size and error caps and perfect success.
\end{theorem}
\begin{proof}
The independent success parameter of
Lemma~\ref{lem:information} is at most
\[
                       p=2\beta+2^{-(c-c_1)B}.
\]
For all large $s$ this is at most $1/3$.
Set $r_*=\min\{B,\log(1/\beta)\}$ and $a_*=\min(1,c-c_1)$.
Then $p\le 3\cdot2^{-a_*r_*}$. By
\eqref{eq:loglower} the lower estimate follows when
$r_*$ is sufficiently large. In the remaining bounded range
use $d_+(1/2\Vert1/3)>0$, which is a lower bound for the
per-coordinate right side of \eqref{eq:information} by
monotonicity in both arguments in this range.

For positive $\beta$ apply Lemma~\ref{lem:partial} separately
at each coordinate. Its size fits the cap since
$\log(h\lambda^a)=o_d(B)$ by \eqref{eq:parameters} and
$h\to\infty$. The entropy of the resulting tuple is at
most the sum of the logarithms of the list sizes. At
$\beta=0$ use the full conjunction of all offered bits.
\end{proof}

The fixed constant $1/8$ keeps the lower estimate away from
the threshold for zero information. For example, at success
$1/2$ and a uniform two-prime mixture, choosing a fair
mixture of unconditional rejection and the program
\eqref{eq:lin} in characteristic two gives zero information
with false positive rate at most $1/4$. Conversely
\eqref{eq:information} and \eqref{eq:mix} show that zero
information requires a false positive rate at least
$1/4-2^{-(c-c_1)B}/2$. In particular the limiting zero
information threshold for this choice of size cap is $1/4$.

\section{Finite dictionaries and lists}\label{sec:dictionary}

When size and false positive caps are imposed on every output,
one can keep just the finite family of admissible acceptance
profiles on the positive domain. There is an exact solution
of the resulting optimization problem in terms of a fractional
cover. We give a proof to specify the quantifiers at partial
success and the relation between information and list size.

\subsection{Fractional coverage}

Let $X$ be a finite nonempty set and $\calA$ a finite family
of tests $A:X\to\{0,1\}$ whose accepting sets cover $X$.
They need not be span programs in this section. Define
\begin{equation}\label{eq:star}
             p_*=\min_\eta\max_{A\in\calA}\eta(A)
                  =\max_q\min_{x\in X}
                                 \Pr_{A\sim q}[A(x)=1].
\end{equation}
The laws $\eta,q$ range over $X,\calA$ respectively.
The equality is finite minimax. We have $0<p_*\le1$.
A fractional cover assigns nonnegative weights to the tests
so that the total weight accepting any one point is at least
one. Dividing a fractional cover by its total weight gives
a law on tests. Conversely dividing a maximizing law in
\eqref{eq:star} by $p_*$ gives a fractional cover.
Thus the minimum total weight is $1/p_*$.

For $u\in[0,1]$ and an integer $L\ge1$, a word
$(A_1,\ldots,A_L)\in\calA^L$ covers $x\in X^L$ if it
accepts at least $\ceil{uL}$ coordinates. Let $M_L$ be the
smallest cardinality of a list covering every tuple.
The corresponding success probability for independent
Bernoulli trials is
\begin{equation}\label{eq:pi}
                  \pi_L=\Pr[\Bin(L,p_*)\ge\ceil{uL}].
\end{equation}

\begin{theorem}\label{thm:dict}
For these definitions the following assertions hold.
\begin{enumerate}
\item Maximized over laws on $X^L$, the least mutual information
of a selector of test words with expected success fraction
at least $u$ is exactly
\[
                          L\,d_+(u\Vert p_*).
\]
A product law attains the maximum.
\item The fractional covering number for the word problem
is $1/\pi_L$, and
\[
        \frac1{\pi_L}\le M_L\le
                  \ceil{\frac{1+L\ln|X|}{\pi_L}}.
\]
In particular $\lim_{L\to\infty}L^{-1}\log M_L
=d_+(u\Vert p_*)$.
\item For a randomized list of $M$ words drawn before seeing
the input, the optimal worst-input probability of covering
the input lies between
\[
             1-(1-\pi_L)^M\quad\text{and}\quad
                              \min(1,M\pi_L).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Fix optimal $\eta$ and $q$ in \eqref{eq:star}.
Under $\eta^{\otimes L}$ the argument of
Lemma~\ref{lem:information} applies with
$\E\eta(A_i)\le p_*$ for every marginal program law.
This gives the lower bound of the first assertion.

For the reverse bound take any law on $X^L$, allowing
arbitrary dependence. On seeing one coordinate $x$, let
$p_x=\Pr_{A\sim q}[A(x)=1]\ge p_*$. If $p_x\ge u$, use
$q_x=q$. Otherwise increase the probability of the
accepting tests to $u$, retaining the conditional laws of
$q$ within each class of positive new mass. This is possible
since $p_x>0$ and in this case $p_x<1$. It gives
\[
              D(q_x\Vert q)=d_+(u\Vert p_x)
                                      \le d_+(u\Vert p_*).
\]
Draw the outputs independently given the input tuple using
these laws. Every coordinate has conditional success at
least $u$. Write $Q$ for the output marginal and $Z^L$ for
the input. Expanding the logarithm of the density ratio
through $Q$ gives
\[
  \E_{Z^L}D\left(\bigotimes_i q_{Z_i}\Big\Vert q^{\otimes L}\right)
                 = I(Z^L;C)+D(Q\Vert q^{\otimes L}).
\]
The left side is at most $L d_+(u\Vert p_*)$ by addition
of divergences of products. Nonnegativity proves the upper
bound.

For a fixed word of tests, on $\eta^{\otimes L}$ the
individual successes are independent with probabilities at
most $p_*$. The probability of covering is at most $\pi_L$,
by coupling each success with a uniform random variable
compared to its probability and to $p_*$. Conversely,
for every fixed input tuple, an independent word from
$q^{\otimes L}$ has independent success probabilities at
least $p_*$ and covers with probability at least $\pi_L$.
Using \eqref{eq:star} for the word problem gives exactly
$1/\pi_L$ for the fractional covering number. This also
lower-bounds the integral covering number.

Draw $M$ words independently according to $q^{\otimes L}$.
The probability of missing a fixed tuple is at most
$(1-\pi_L)^M$. Taking $M$ as in the displayed upper bound
on $M_L$ makes the sum of these probabilities over $X^L$
at most $e^{-1}$. Some list covers every tuple. The same
construction proves the randomized lower bound. For its
upper bound, average the coverage of any random list under
$\eta^{\otimes L}$. Even conditional on the list the union
bound gives at most $M\pi_L$. Some tuple has coverage
probability at most this average.

Finally, for $0<p_*<1$ and $j=0,\ldots,L$ the binomial
mass at $j$ lies between
\[
       \frac{2^{-L d(j/L\Vert p_*)}}{L+1}
                     \quad\text{and}\quad
                    2^{-L d(j/L\Vert p_*)}.
\]
Indeed at parameter $j/L$ this mass is maximal among the
$L+1$ possible outcomes, as follows by taking successive
ratios. Thus it lies between $1/(L+1)$ and one, and the
change of parameter gives exactly the displayed exponential
factor. Summing over the tail costs at most a factor $L+1$
over its largest mass. By continuity and minimization over
$j/L\ge u$, $-L^{-1}\log\pi_L$ tends to
$d_+(u\Vert p_*)$. The extra factor in the integral cover
bound is subexponential. For $p_*=1$ the assertions follow
directly, and a quota of zero always succeeds.
\end{proof}

The two operational requirements are different. Expected
success uses a randomized output chosen after seeing the
input, and the information bound is exact at finite length.
A deterministic list must supply a successful word for every
tuple at the prescribed integer quota. Fractional coverage
is exact also in the latter problem, but rounding may
introduce the logarithmic factor in the bound on $M_L$.

\subsection{Size caps and false positive caps}

In the two-prime construction let $X$ be the positive orbit.
Let the dictionary consist of the profiles on $X$ of all
monotone programs of size at most $W$ and false positive
probability at most $\beta$ under the mixture, allowing
arbitrary fields. Retain one admissible program for each
profile. Suppose $h\le W$ so that the exact conjunctions
cover $X$. The family of profiles is invariant under the
symbol permutations $\Gamma$, since both negative orbits
are invariant.

\begin{proposition}\label{prop:dictlaw}
In this application
\begin{equation}\label{eq:dictlaw}
                    p_*=\max_{A\in\calA}\mu(A).
\end{equation}
For $W=2^{c_1B}$ with $0<c_1<c$ fixed and
$0\le\beta\le1/8$, one has
\[
          \log(1/p_*)=\Theta_{d,c_1}
                             \big(\min\{B,\log(1/\beta)\}\big)
\]
uniformly for sufficiently large $s$.
\end{proposition}
\begin{proof}
Average a minimizing $\eta$ of \eqref{eq:star} over $\Gamma$.
By convexity and invariance the result is still minimizing,
and transitivity makes it uniform on $X$. This proves
\eqref{eq:dictlaw}. By \eqref{eq:mix},
$p_*\le 2\beta+2^{-(c-c_1)B}$. The same two ranges used in
the proof of Theorem~\ref{thm:allrates} give the claimed
lower bound on $\log(1/p_*)$. For the reverse bound the
lists in Lemma~\ref{lem:partial} cover $X$ at the given
caps, and for $\beta=0$ the conjunctions do so. Their
cardinalities upper-bound the fractional covering number.
\end{proof}

In this case $\mu^{\otimes L}$ is thus a maximizing law in
the information problem of Theorem~\ref{thm:dict}. If
$\beta$ tends to zero with $s$ and $u>0$ is fixed, the
per-coordinate information and the limiting list exponent
are both of order $\min\{B,\log(1/\beta)\}$, with constants
also depending on $u$. Here the limiting list exponent is
first computed with the restriction and the caps fixed, and
then compared across restrictions. The proof does not require
a uniform speed of convergence of the list exponent over
growing input domains.

\subsection{A distinction between lists and simultaneous execution}

The output of a selector or an element of a list is a word
of $L$ tests. Each test is applied to the corresponding
coordinate. A single span program receiving all $L$ inputs
at once might share vectors among several tasks. The
information statements proved here charge dependence of the
chosen descriptions on their inputs. They place no restriction
on an alternative representation that does not return
individual tests. In particular the direct sum in
Lemma~\ref{lem:information} is a consequence of entropy and
independence, with no assumed additivity of span size.

\section{The cost per edge}\label{sec:multiplicity}

When the clique omits very few vertices, the relevance term
in \eqref{eq:w} may be larger than $B$. In this range it is
useful to retain the cost of a single label. A program on
the full cube must work under many different settings of
the other edges, so we can charge disjoint sets of labels
separately using \eqref{eq:sum}.

For a program $A$ and edge $e$ let $w_e(A)$ count vectors
labelled by that edge in either polarity. Define $w_E(A)$
as the sum over $E$. Consider the minimum
\[
     C_F(E)=\min_A w_E(A)
\]
over all exact programs on the full cube using only positive
labels on $E$. No cost is assigned here to vectors on other
bits. The same program must work on all inputs. We consider
$p=|E|\ge1$.

\begin{theorem}\label{thm:per}
For fixed $d$ there are $c_d,C_d>0$ and $k_0(d)$ such
that for $k\ge k_0(d)$,
\begin{equation}\label{eq:per}
  c_d\,2^{c_dB}\ \le\ \frac{C_F(E)}{p}
       \ \le\ e_F(v)\,2^{C_dB}.
\end{equation}
The upper bound can be realized with the indicated cost
on \emph{every} edge of $E$ separately. For a program
admissible on $E$ the lower bound applies simultaneously
to every nonempty subset of $E$, with its own $p,t,B$.
\end{theorem}

\begin{proof}
The program for \eqref{eq:large} uses at most
$e_F(v)\binom{dq}q$ vectors per edge by
Corollary~\ref{cor:trans} and duality. In the other
construction, \eqref{eq:enumerate}, an edge of $E$ appears
at most once per term. The tests of $f(x[U])$ have no
vectors on $E$. Comparing the two bounds gives the upper
estimate, with the same choice of construction for every
edge.

For the lower estimate every edge is relevant, so
$w_E(A)\ge p$. Whenever $s$ is sufficiently large, the
one-group case of \eqref{eq:sum} gives
$w_E(A)\ge 2^{cB}$ for a fixed $c>0$ depending only on $d$.
First suppose $q\ge\min(k,t)$, so $s=\min(k,t)$.
If $s=t$, then $\log p\le d\log t=o(B)$ as $s$ grows,
since $B\ge s$. If $s=k$, then $R=\min(t,q)\ge k$ and
$t\le2R$. By Lemma~\ref{lem:scale},
\[
 \frac{\log p}{B}
 \le\frac{d(1+\log k+\log(R/k))}
             {k\log(1+R/k)}
 \le\frac{d(2+\log k)}{k}.
\]
Thus $w_E(A)\ge p\,2^{cB/2}$ for large $s$ in this case.

Now suppose $q<\min(k,t)$, so $s=q$ and $B=q$.
For large $q$ split $E$ into groups of $q^d$ edges and
discard any remainder. If $p<q^d$, take just one group
consisting of all of $E$. In either case there are at least
$p/(2q^d)$ groups. Each meets at least $q$ vertices,
since fewer vertices support fewer than $q^d$ edges and
$t>q$ in the one-group exception. Therefore $s_i=B_i=q$
in \eqref{eq:sum}, giving
\[
                  w_E(A)\ge\frac{p}{2q^d}2^{cq}
                                \ge p\,2^{cq/2}
\]
for large $q$.

Choose $k_0$ above both thresholds on $s$. In the remaining
cases either $t$ or $q$ is bounded in terms of $d$, so
$B$ is bounded. Relevance completes the proof after
decreasing $c_d$. A program admissible on $E$ is admissible
on every subset, giving the simultaneous statement.
\end{proof}

The threshold on $k$ in this result has a purpose. When
$k=d$ the function is an OR and a single vector for each
label suffices, even though $B$ can grow. The cost in
\eqref{eq:per} concerns only the vectors on the specified
edges. In the enumeration construction the cost of the
other labels may be large.

\subsection{A finite-field contribution}

The factor $e_F(v)$ has a concrete effect near the endpoint.
We recall the threshold lower bound of Karchmer and
Wigderson \cite{KWspan} in a form that keeps the size of the
ground field explicit.

\begin{lemma}\label{lem:two}
A monotone program over a finite field of order $Q$ for
the threshold of two out of $r\ge2$ bits uses at least
$r\log_Q r$ vectors.
\end{lemma}
\begin{proof}
For bit $i$ let $V_i$ be the space spanned by its vectors.
The target $\tau$ lies outside each $V_i$ but belongs to
$V_i+V_j$ for distinct $i,j$. Choose uniformly a linear
functional taking value one on $\tau$. The event of
vanishing on $V_i$ has probability $Q^{-\dim V_i}$,
by extending a basis of $V_i$ together with $\tau$ to a
basis of the ambient space. These events are pairwise
disjoint. Consequently $\sum_i Q^{-\dim V_i}\le1$.
The arithmetic-geometric mean inequality gives
$\sum_i\dim V_i\ge r\log_Q r$, as required.
\end{proof}

\begin{corollary}\label{cor:per}
For $1\le q=v-k\le k$ there are positive constants
$a_d,b_d$ such that the full monotone span size satisfies
\begin{equation}\label{eq:fieldcost}
 a_d\left(e_F(v)+2^{a_d q}\right)
 \ \le\ \frac{\msp_F(f_{v,k,d})}{\binom vd}
 \ \le\ e_F(v)2^{b_d q}.
\end{equation}
In particular for each fixed positive $q$ the size is of
order $\binom vd e_F(v)$, with constants depending on $q,d$.
For $q=0$ it is exactly $\binom vd$.
\end{corollary}

\begin{proof}
The upper bound and exponential lower term follow from
Theorem~\ref{thm:per}, since $t=v$ and $B=q$. The finitely
many cases of smaller $k$ have bounded $v$ and can be
included by relevance and \eqref{eq:large}. For infinite
fields the first lower term is automatic.

For a finite field of order $Q$, let $m=\floor{v/d}$.
If $q>m/2$, then $e_F(v)\le1+\log v=O_d(2^{c_dq})$,
so it suffices to treat $1\le q\le m/2$.
Dualize the program to one for $\tau(H)>q$, and take an
ordered matching of $m$ edges. Fix its first $q-1$ edges
present, and every edge outside the matching absent.
A matching has transversal number equal to its number of
present edges. On the remaining $r=m-q+1$ bits the
predicate is therefore a threshold of two. By projection
and Lemma~\ref{lem:two} the total cost on these labels of
the dual program is at least $r\log_Q r$, and relevance
gives at least $r$.

Take the average over matchings obtained by uniformly
permuting the vertices of one ordered matching. Each edge
occurs among the last $r$ with probability $r/\binom vd$.
The size divided by $\binom vd$ is therefore at least
$\max(1,\log_Q r)$. Since $r\ge v/(4d)$ this is at least
a positive constant depending only on $d$ times $e_F(v)$.
Combining the two lower estimates proves
\eqref{eq:fieldcost}. At $q=0$ the function is the
conjunction of all edges, giving equality by relevance.
\end{proof}

For instance, for a fixed finite field the cost per edge
jumps from one at $k=v$ to order $\log v$ at $k=v-1$.
Over an infinite field it remains bounded at both thresholds.
Thus two fields with the same order of logarithmic size in
Theorem~\ref{thm:main} can have different asymptotic costs
even at adjacent thresholds.

\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\small

\bibitem{AB}
N.~Alon and R.~B. Boppana.
The monotone circuit complexity of Boolean functions.
\emph{Combinatorica} \textbf{7} (1987), 1--22.

\bibitem{BGK}
L.~Babai, A.~G\'al, J.~Koll\'ar, L.~R\'onyai, T.~Szab\'o and
A.~Wigderson.
\href{https://doi.org/10.1145/237814.238010}{Extremal bipartite
graphs and superpolynomial lower bounds for monotone span programs}.
In \emph{STOC}, 1996, 603--611.

\bibitem{BGW}
L.~Babai, A.~G\'al and A.~Wigderson.
\href{https://doi.org/10.1007/s004930050058}{Superpolynomial
lower bounds for monotone span programs}.
\emph{Combinatorica} \textbf{19} (1999), 301--319.

\bibitem{BGP}
A.~Beimel, A.~G\'al and M.~Paterson.
\href{https://doi.org/10.1007/BF01202040}{Lower bounds for
monotone span programs}.
\emph{Computational Complexity} \textbf{6} (1996), 29--45.

\bibitem{BW}
A.~Beimel and E.~Weinreb.
\href{https://doi.org/10.1137/S0097539704444038}{Separating the
power of monotone span programs over different fields}.
\emph{SIAM Journal on Computing} \textbf{34} (2005), 1196--1215.

\bibitem{BB}
S.~Ben-David and E.~Blais.
A new minimax theorem for randomized algorithms.
\href{https://arxiv.org/abs/2002.10802}{arXiv:2002.10802}, 2020.

\bibitem{BM}
J.~B{\l}asiok and L.~Meierh\"ofer.
Hardness of clique approximation for monotone circuits.
\href{https://arxiv.org/abs/2501.09545}{arXiv:2501.09545}, 2025.

\bibitem{CKR}
B.~P. Cavalar, M.~Kumar and B.~Rossman.
Monotone circuit lower bounds from robust sunflowers.
\href{https://arxiv.org/abs/2012.03883}{arXiv:2012.03883}, 2020.

\bibitem{CT}
T.~M. Cover and J.~A. Thomas.
\emph{Elements of Information Theory}, second edition.
Wiley, 2006.

\bibitem{CKLMS}
I.~Csisz\'ar, J.~K\"orner, L.~Lov\'asz, K.~Marton and G.~Simonyi.
\href{https://www.renyi.hu/~simonyi/csklms.pdf}{Entropy
splitting for antiblocking corners and perfect graphs}.
\emph{Combinatorica} \textbf{10} (1990), 27--40.

\bibitem{Eisenbud}
D.~Eisenbud.
\emph{Commutative Algebra with a View Toward Algebraic Geometry}.
Graduate Texts in Mathematics 150, Springer, 1995.

\bibitem{Gal}
A.~G\'al.
\href{https://doi.org/10.1007/s000370100001}{A characterization
of span program size and improved lower bounds for monotone span
programs}.
\emph{Computational Complexity} \textbf{10} (2001), 277--296.

\bibitem{GP}
A.~G\'al and P.~Pudl\'ak.
\href{https://doi.org/10.1016/S0020-0190(03)00334-X}{A note on
monotone complexity and the rank of matrices}.
\emph{Information Processing Letters} \textbf{87} (2003), 321--326.

\bibitem{IJ}
T.~Ito and S.~Jeffery.
Approximate span programs.
\href{https://arxiv.org/abs/1507.00432}{arXiv:1507.00432}, 2015.

\bibitem{Jeffery}
S.~Jeffery.
Span programs and quantum space complexity.
\href{https://arxiv.org/abs/1908.04232}{arXiv:1908.04232}, 2019.

\bibitem{KW}
M.~Karchmer and A.~Wigderson.
\href{https://doi.org/10.1137/0403021}{Monotone circuits for
connectivity require super-logarithmic depth}.
\emph{SIAM Journal on Discrete Mathematics} \textbf{3} (1990),
255--265.

\bibitem{KWspan}
M.~Karchmer and A.~Wigderson.
\href{https://doi.org/10.1109/SCT.1993.336536}{On span programs}.
In \emph{Structure in Complexity Theory}, 1993, 102--111.

\bibitem{Korner}
J.~K\"orner.
Coding of an information source having ambiguous alphabet and
the entropy of graphs.
In \emph{Sixth Prague Conference on Information Theory},
1973, 411--425.

\bibitem{Lovasz}
L.~Lov\'asz.
\href{https://doi.org/10.1016/0012-365X(75)90058-8}{On the
ratio of optimal integral and fractional covers}.
\emph{Discrete Mathematics} \textbf{13} (1975), 383--390.

\bibitem{PR17}
T.~Pitassi and R.~Robere.
\href{https://www.cs.toronto.edu/~toni/Papers/rp-stoc17.pdf}{Strongly
exponential lower bounds for monotone computation}.
In \emph{STOC}, 2017.

\bibitem{PR18}
T.~Pitassi and R.~Robere.
\href{https://www.cs.toronto.edu/~toni/Papers/pr-stoc18.pdf}{Lifting
Nullstellensatz to monotone span programs over any field}.
In \emph{STOC}, 2018.

\bibitem{RazClique}
A.~A. Razborov.
Lower bounds for the monotone complexity of some Boolean functions.
\emph{Soviet Mathematics Doklady} \textbf{31} (1985), 354--357.

\bibitem{RazMatrix}
A.~A. Razborov.
\href{https://doi.org/10.1007/BF02122698}{Applications of matrix
methods to the theory of lower bounds in computational complexity}.
\emph{Combinatorica} \textbf{10} (1990), 81--93.

\bibitem{RPRC}
R.~Robere, T.~Pitassi, B.~Rossman and S.~A. Cook.
\href{https://www.cs.toronto.edu/~toni/Papers/rprc-span.pdf}{Exponential
lower bounds for monotone span programs}.
In \emph{FOCS}, 2016.

\bibitem{Shannon}
C.~E. Shannon.
Coding theorems for a discrete source with a fidelity criterion.
\emph{IRE National Convention Record} \textbf{7}, part~4
(1959), 142--163.

\bibitem{Sher}
A.~A. Sherstov.
\href{https://doi.org/10.1137/080733644}{The pattern matrix method}.
\emph{SIAM Journal on Computing} \textbf{40} (2011), 1969--2000.

\bibitem{Shesh}
K.~Sheshadri.
Exponential lower bounds for DAG-like Lov\'asz--Schrijver proofs
with squares.
\href{https://arxiv.org/abs/2607.23471v2}{arXiv:2607.23471v2}, 2026.

\bibitem{Stein}
S.~K. Stein.
\href{https://doi.org/10.1016/0097-3165(74)90062-4}{Two
combinatorial covering theorems}.
\emph{Journal of Combinatorial Theory, Series A} \textbf{16}
(1974), 391--397.

\bibitem{Tseitin}
G.~S. Tseitin.
On the complexity of derivation in propositional calculus.
In \emph{Studies in Constructive Mathematics and Mathematical
Logic}, Part~II, 1968.

\bibitem{vN}
J.~von Neumann.
Zur Theorie der Gesellschaftsspiele.
\emph{Mathematische Annalen} \textbf{100} (1928), 295--320.

\bibitem{Yao}
A.~C. Yao.
Probabilistic computations: Toward a unified measure of
complexity.
In \emph{FOCS}, 1977, 222--227.

\end{thebibliography}
\end{document}